\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem*{thmzero}{Theorem 0}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\range}{\operatorname{range}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\inftynorm}[1]{\lVert #1\rVert_\infty}
\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Near-duplicate coordinates and low rank in Gaussian approximation over rectangles},pdfauthor={Sen Zhang}}

\title[Near-duplicate coordinates and low rank]{Near-duplicate coordinates and low rank\\ in Gaussian approximation over rectangles}
\author{Sen Zhang}
\address{Nanjing University of Industry Technology}
\email{szhang@niit.edu.cn}
\date{18 December 2026, revised 23 December 2026}

\begin{document}

\begin{abstract}
Let $W$ be a sum of independent centered random vectors in $\R^p$, each bounded by $\delta$ in the maximum norm. Suppose each coordinate of $W$ has variance one. Let $Z$ be centered Gaussian with the same covariance $\Sigma$. The sharp worst-case bound for the rectangle distance $\rho$ is $C\min\{1,\delta gL\}$, where $g=\E\inftynorm{Z}$ and $L=\log(ep)$. We give two refinements for structured arrays.

First, if every coordinate lies within signed Gaussian distance $\tau$ of a single coordinate, then $\rho\le C\min\{1,\delta+\tau\sqrt L+\delta L/\log(e+\delta^2L/\tau^2)\}$, whatever mechanism produces the near-duplicates. A rare-jump model shows that the Bennett term is necessary. With $g\to\sqrt{2/\pi}$ it realizes every intermediate order between $\delta$ and $\delta L$. For every $p\ge2$ we also construct two arrays with the same covariance and common bound $\delta=p^{-1/2}$ whose errors have orders $\delta$ and $\delta L/\log L$ as $p\to\infty$. A compression inequality handles several clusters.

Second, $\rho\le C\min\{1,\delta g\,\rank\Sigma\}$, with no lower bound on the nonzero eigenvalues of $\Sigma$, and a spectral refinement allows full rank. By comparison, bounding the size of the whitened summands in convex-set Berry--Esseen inequalities can incur a condition-number factor. We give a rank-two example in which the convex-set distance stays above $0.19$ while the rectangle distance tends to zero.

The rank bounds use a recent Wasserstein central limit theorem of Fang, Su, Wang and Wang.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Setting}
Throughout, $\xi_1,\dots,\xi_n$ are independent centered random vectors in $\R^p$, and
\begin{equation}\label{eq:H}\tag{H}
\inftynorm{\xi_i}\le\delta\ \text{a.s.},\qquad W=\sum_{i=1}^n\xi_i,\qquad \Sigma=\Cov(W),\qquad \Sigma_{jj}=1\ (j\le p),\qquad Z\sim N(0,\Sigma).
\end{equation}
The summands need not be identically distributed, the coordinates of one summand may be dependent, and $\Sigma$ may be singular. We write
\[
g=\E\inftynorm{Z},\qquad L=\log(ep),
\]
and, for random vectors $X,Y$ in $\R^d$,
\[
\rho(X,Y)=\sup_{A\in\cR_d}\abs{\P(X\in A)-\P(Y\in A)},
\]
where $\cR_d$ is the class of rectangles $\prod_{j\le d}I_j$ with $I_j\subseteq\R$ intervals (open, closed or half-open, bounded or not). Every coordinate of $Z$ is standard normal, so $\sqrt{2/\pi}\le g\le\sqrt{2\log(2p)}\le\sqrt{2L}$.

\begin{thmzero}[\cite{CCKK,HC}]
There is an absolute constant $C_*$ such that, under \eqref{eq:H}, $\rho(W,Z)\le C_*\min\{1,\delta gL\}$.
\end{thmzero}

This bound was conjectured by Chernozhukov, Chetverikov, Kato and Koike \cite[v1, Conjecture~1]{CCKK}. Its proof was announced on 12 December 2026 in the second version of \cite{CCKK} and, independently, by He and Cheng \cite[Theorem~1.1]{HC}. Theorem~4 of \cite{CCKK} constructs centrally symmetric arrays with $\rho(W,Z)\ge c\,\delta gL$, with Gaussian widths ranging from order one to order $\sqrt L$. So Theorem~0 is sharp in the worst case over covariance matrices in these width regimes.

As observed in \cite[after Theorem~4]{CCKK} and \cite[Section~1.1]{HC}, two sequences with the same limiting Gaussian width can have different rates. When all coordinates coincide, rectangles reduce to intervals and the scalar Berry--Esseen theorem gives $\rho\le C\delta$, while $\delta gL\asymp\delta L$. We quantify what happens between these extremes. We bound the cost of replacing coordinates by signed representatives and identify a family where rare jumps attain the resulting Bennett term. We also give a separate bound in terms of the rank, uniform in the positive eigenvalues of $\Sigma$.

\subsection{Near-duplicate coordinates}\label{subsec:intro-dup}
Fix a nonempty set $J\subseteq[p]$ of representatives, $q=\abs J$, a map $\pi:[p]\to J$ with $\pi(k)=k$ for $k\in J$, and signs $s_j\in\{\pm1\}$ with $s_k=1$ for $k\in J$. Put
\begin{equation}\label{eq:cluster}
D(x)=\max_{j\le p}\abs{x_j-s_jx_{\pi(j)}},\qquad \tau=\max_{j\le p}\sd\bigl(Z_j-s_jZ_{\pi(j)}\bigr),\qquad w=\E D(Z),
\end{equation}
and $g_J=\E\inftynorm{Z_J}$, $L_J=\log(eq)$. Thus $D$ is a seminorm and $\tau$ is the largest signed distance, in the Gaussian $L^2$ metric, from a coordinate to its representative.

\begin{theorem}[Near rank one]\label{thm:rank-one}
Assume \eqref{eq:H} and let $J=\{j_0\}$, that is, $\sd(Z_j-s_jZ_{j_0})\le\tau$ for every $j$. Then
\begin{equation}\label{eq:rank-one}
\rho(W,Z)\le C\min\Bigl\{1,\ \delta+\tau\sqrt L+\frac{\delta L}{\log(e+\delta^2L/\tau^2)}\Bigr\},
\end{equation}
where $C$ is an absolute constant and the last term is read as $0$ when $\tau=0$.
\end{theorem}

No structure is assumed on how the near-duplicates arise. For instance, a common factor and independent residuals are not required. Since $g\le\sqrt{2/\pi}+\tau\sqrt{2L}$, the width is $\sqrt{2/\pi}+o(1)$ as soon as $\tau\sqrt L\to0$, and then $\delta gL\asymp\delta L$. In that regime \eqref{eq:rank-one} gives:
\begin{itemize}
\item $\rho\le C\delta L/\log(e+L)$ if $\tau\le\delta$;
\item $\rho\le C_a\delta$, independently of $p$, if $\tau\le\delta p^{-a}$ for a fixed $a>0$.
\end{itemize}
When $g$ stays bounded and $\tau\ge\delta\sqrt L$, this expression gives no improvement in order over Theorem~0.

The next result shows that the Bennett-type term in \eqref{eq:rank-one} is necessary.

\begin{theorem}[Matching lower bound]\label{thm:lower}
Let $\lambda=\lambda_m>0$ satisfy
\begin{equation}\label{eq:lambda}
\lambda/L\to0,\qquad J_m:=\log(e+L/\lambda)=o(L),\qquad L=\log(em).
\end{equation}
For every sufficiently large $m$ there is an array satisfying \eqref{eq:H} with $p=m$, $\delta=m^{-1/2}$, $g\to\sqrt{2/\pi}$ and $\tau\le\sqrt2\,\delta\sqrt\lambda$, such that
\[
c\,\frac{\delta L}{J_m}\le\rho(W,Z)\le C\,\frac{\delta L}{J_m},
\]
where $c,C>0$ are absolute constants. In fact, $\liminf_m \rho(W,Z)J_m/(\delta L)\ge 1/(32\sqrt{2\pi})$.
\end{theorem}

Two consequences follow.
\begin{itemize}
\item For any $h_m\to\infty$ with $h_m=o(L)$, choosing $\lambda=L/(\exp(L/h_m)-e)$ for large $m$ gives $J_m=L/h_m$ and $\lambda/L\to0$. This realizes $\rho\asymp\delta h_m$ while $g\to\sqrt{2/\pi}$.
\item The Bennett term cannot be replaced by a purely Gaussian quantity such as $w$ or $\tau\sqrt L$: in this model $w\le\tau\sqrt{2L}=o(\delta L/J_m)$.
\end{itemize}

We can also keep the covariance identical at every dimension. Corollary~\ref{cor:same} compares the rare-jump array with a sign array at $\lambda=1/L$. The two rectangle distances differ by a factor of order $L/\log L$.

For several representatives we prove an unconditional compression inequality (Theorem~\ref{thm:compression}). Its two-block argument, combined with Theorem~0 applied to the representatives and to the two blocks, gives the following.

\begin{theorem}[Compression combined with Theorem~0]\label{thm:combined}
Assume \eqref{eq:H} and Theorem~0. For every choice of $J,\pi,(s_j)$,
\[
\rho(W,Z)\le C\min\Bigl\{1,\ g_J\Bigl[\delta L_J+\tau\sqrt L+\frac{\delta L}{\log(e+\delta^2L/\tau^2)}\Bigr]\Bigr\},
\]
where $C$ depends only on $C_*$.
\end{theorem}

We use the zero-radius convention of Theorem~\ref{thm:rank-one} throughout. For $\tau>0$, compare the rates before truncation at $1$. Since $g_J\le g$, the ratio of $\delta gL$ to the untruncated rate in Theorem~\ref{thm:combined} is at least
\[
c\min\Bigl\{\frac{L}{L_J},\ \frac{\delta\sqrt L}{\tau},\ \log\Bigl(e+\frac{\delta^2L}{\tau^2}\Bigr)\Bigr\}.
\]
This gives a gain when the displayed factor is large and the original rate is at most one. The $p-q$ additional coordinates enter through the within-cluster terms. Example~\ref{ex:blocks} gives a case where the gain is of order $\log L$ while $q\to\infty$.

\subsection{Low rank}\label{subsec:intro-rank}
Let $r=\rank\Sigma$ and $E=\range\Sigma$. Every $\xi_i$ lies in $E$ almost surely (Lemma~\ref{lem:john}), and $\inftynorm\cdot$ is a norm on $E$. Let $T:E\to\R^r$ be a linear map sending the maximal-volume ellipsoid inscribed in $\{x\in E:\inftynorm x\le1\}$ onto the Euclidean unit ball. We call it the John map; it is unique up to an orthogonal transformation of $\R^r$. Put $\beta_J=\max_i\esssup\abs{T\xi_i}_2$. Lemma~\ref{lem:john} shows that $\beta_J\le\delta\sqrt r$.

\begin{theorem}[Rank]\label{thm:rank}
Under \eqref{eq:H},
\[
\rho(W,Z)\le C\min\bigl\{1,\ g(\delta+\beta_J\sqrt r)\bigr\}\le 2C\min\{1,\ \delta g\,r\}.
\]
Consequently
\[
\rho(W,Z)\le C\min\{1,\delta r^{3/2}\},
\]
and, combined with Theorem~0,
\[
\rho(W,Z)\le C\min\bigl\{1,\delta g\min\{r,L\}\bigr\}.
\]
\end{theorem}

The bound needs no lower bound on the nonzero eigenvalues of $\Sigma$. For $r=1$ it reduces to the Berry--Esseen bound $C\delta$.

Allowing an arbitrary Euclidean structure that dominates the maximum norm leads to a spectral version, which also covers full-rank $\Sigma$.

\begin{theorem}[Spectral truncation]\label{thm:spectral}
Assume \eqref{eq:H}. Let $T:E\to\R^r$ be a linear isomorphism with $\inftynorm x\le\abs{Tx}_2$ for all $x\in E$. Put
\[
\beta_T=\max_i\esssup\abs{T\xi_i}_2,\qquad S_T=\Cov(TW),\qquad Q_T=\sum_{j=1}^r\min\{\lambda_j(S_T),\,8\beta_T^2\},
\]
with the eigenvalues of $S_T$ listed in decreasing order. Suppose that $\delta\sqrt L\le1/4$ or $\beta_T(\tr S_T)^{1/2}\le1/2$. Then
\[
\rho(W,Z)\le C\min\bigl\{1,\ g(\delta+\sqrt{Q_T})\bigr\}.
\]
\end{theorem}

For every $k$, $Q_T\le8\beta_T^2k+\sum_{j>k}\lambda_j(S_T)$. So the bound is small when $S_T$ has a small spectral tail in some norm-dominating Euclidean structure, even if $\Sigma$ has full rank. For the John map, $Q_T\le8\beta_J^2r$ and $\tr S_T=r$. This gives the rank estimate when $\beta_J\sqrt r\le1/2$. Otherwise that estimate follows from $\rho\le1$ and $g\ge\sqrt{2/\pi}$.

Theorems~\ref{thm:rank} and~\ref{thm:spectral} rely on a Wasserstein bound of Fang, Su, Wang and Wang \cite{FSWW}. It applies to non-identically distributed bounded summands with arbitrary covariance and has no logarithmic factor (Lemma~\ref{lem:fsww}).

\subsection{Comparison with convex-set bounds}\label{subsec:intro-convex}
Rank-dependent bounds that do not depend on $p$ also follow from Berry--Esseen theorems over convex sets \cite{Bentkus,Raic,Ling,Zhilova} applied after whitening. Proposition~\ref{prop:convex} records what they give. Using the fourth-moment bound of Zhilova \cite{Zhilova},
\[
\rho(W,Z)\le 16.88\,\beta_w\sqrt r\le 17\,\delta r\sqrt\kappa,
\]
where $\beta_w$ is the envelope of the whitened summands and $\kappa$ is the condition number of $\Sigma$ on its range. The simplified rank bound replaces $\sqrt\kappa$ in the last expression by $g\le\sqrt r$. The first expression retains information on the particular summands.

The comparison depends on the covariance and the class of test sets.
\begin{itemize}
\item If $\kappa\le g^2$, the last convex-set estimate is at least as good as the simplified rank estimate up to constants.
\item Example~\ref{ex:convex} is a rank-two array in which the distance over half-planes stays above $0.19$ while $\rho(W,Z)\to0$.
\end{itemize}

\subsection{Related work}
Gaussian approximation over rectangles in high dimensions goes back to Chernozhukov, Chetverikov and Kato \cite{CCK13,CCK17}. Near-$n^{-1/2}$ rates under various conditions were obtained in \cite{CCKK22,FK21,Lopes22}. The sharp rate in Theorem~0 is the subject of \cite{CCKK,HC}.

Results that use low-dimensional structure differ from ours in setting or in the parameter that enters:
\begin{itemize}
\item Fang and Koike \cite{FK-logconcave} treat i.i.d.\ log-concave summands with covariance of rank $r$. The rank enters through the Poincar\'e constant of isotropic log-concave measures on $\R^r$, which is polylogarithmic in $r$ by Klartag and Lehec \cite{KL}. Factors of $\log d$ remain.
\item Fang, Koike, Liu and Zhao \cite{FKLZ} allow degenerate covariance, but require every two and three coordinates to be uniformly non-degenerate. This excludes near-duplicate pairs.
\item Lopes \cite{Lopes22} requires a lower bound on the smallest eigenvalue of the correlation matrix.
\item Giessing \cite{Giessing} obtains bounds free of $\log p$ for the maximum statistic $\inftynorm W$ (centered cubes), in terms of the variance of $\inftynorm Z$.
\end{itemize}
Chernozhukov and Koike \cite[Theorem~4]{CK} also use two independent blocks to obtain a rectangle CLT. Their theorem assumes i.i.d.\ isotropic inputs with a weak Stein kernel and requires a density and an integrable weak score for one block. Here a variance split allows the other block to supply a boundary estimate even for discrete summands.

We found no rectangle bound that is linear in the sup-norm envelope, depends on the dimension only through the rank or a spectral quantity, and is free of the conditioning of $\Sigma$. Our search was not exhaustive.

Wasserstein bounds for bounded summands by Zhai \cite{Zhai} and Eldan, Mikulincer and Zhai \cite{EMZ} (i.i.d.\ summands) contain a factor $\log n$. Bonis \cite{Bonis} attains the optimal order only in the isotropic case. The bound of \cite{FSWW} has none of these restrictions, which is what Theorems~\ref{thm:rank} and~\ref{thm:spectral} need.

The rare-jump construction in Theorem~\ref{thm:lower} resembles the mechanism of the lower bounds in \cite[Section~4]{CCKK}, which combines a leading component with a rare shift. Those constructions prove lower bounds of order $\delta gL$ in given width regimes; \cite{CCKK} notes that the error can be smaller for a particular covariance of the same width. Theorem~\ref{thm:lower} matches our upper bound for a particular family at an order below $\delta gL$. The covariance by itself does not specify the error of an individual array, as Corollary~\ref{cor:same} shows.

\subsection{Status of the inputs}\label{sec:status}
We use the following recent preprints. References to \cite{CCKK} use the numbering of v2 unless otherwise indicated.
\begin{itemize}
\item \emph{Lemma~1 of \cite{CCKK}} (the rectangle case is our Lemma~\ref{lem:cckk-ac}) and \emph{Lemma~C.2 of \cite{CCKK}} (our Lemma~\ref{lem:maxima}(a)) are not used as inputs. We prove both, with explicit constants, by a resampling argument and by a log-sum-exp comparison. The authors of \cite{CCKK} report a Lean formalization of their named results; we have not checked it.
\item No scalar Berry--Esseen theorem with an explicit constant is used. The scalar estimates we need are proved in Lemma~\ref{lem:scalar} by Stein's method.
\item \emph{Theorem~0} controls both the block layers and the representatives in Theorem~\ref{thm:combined}, hence also the bound in Example~\ref{ex:blocks}. It gives the last bound in Theorem~\ref{thm:rank}.
\item \emph{Theorem~2.1 of \cite{FSWW}} is used in Theorems~\ref{thm:rank} and~\ref{thm:spectral}, and for the convex-set bound in Section~\ref{sec:convex} and Appendix~\ref{app:fourth}.
\item \emph{The convex-set bounds of \cite{Ling,Zhilova}} are used only in the comparison of Section~\ref{sec:convex}. Appendix~\ref{app:fourth} proves the bound of \cite{Zhilova} with the same constant.
\end{itemize}
Theorems~\ref{thm:rank-one} and~\ref{thm:lower} and Corollary~\ref{cor:same} do not require Theorem~0 or the Wasserstein bound of \cite{FSWW}.

\subsection{Notation}
$C,c$ denote positive absolute constants whose values may change from line to line. We write $\abs\cdot_2$ for the Euclidean norm and $\sd(X)=\Var(X)^{1/2}$.

A \emph{closed rectangle} $A=\prod_{j\le d}[\alpha_j,\beta_j]$ is given by thresholds $\alpha_j\in[-\infty,\infty)$ and $\beta_j\in(-\infty,\infty]$; an infinite endpoint is excluded from the interval. We allow $\alpha_j>\beta_j$, in which case $A$ is empty; the sets below are defined through the thresholds. For $u\ge0$ put
\[
A^{+u}=\prod_j[\alpha_j-u,\beta_j+u],\qquad A^{-u}=\prod_j[\alpha_j+u,\beta_j-u],
\]
where a factor $[s,t]$ with $s>t$ is empty. Every rectangle in $\cR_d$ is an increasing limit of closed rectangles, so suprema over $\cR_d$ may be taken over closed rectangles. Lemma~\ref{lem:cckk-ac} below holds for all thresholds, empty rectangles included.

The \emph{maximal violation} of a closed rectangle is
\[
M_A(x)=\max_j\max\{x_j-\beta_j,\ \alpha_j-x_j\},
\]
where terms with infinite thresholds are omitted and $M_A\equiv-\infty$ if all are omitted. Then
\begin{equation}\label{eq:violation}
A=\{M_A\le0\},\qquad A^{+t}=\{M_A\le t\},\qquad \{\abs{M_A}\le t\}\subseteq A^{+t'}\setminus A^{-t'}\quad(0\le t<t').
\end{equation}

\section{Tools}

\subsection{Boundary layers}
The following is the rectangle case of \cite[Lemma~1]{CCKK} (v2). There the faces are $\pm e_j$, and the norm $\norm\cdot_U$ is the maximum norm over the retained faces, which is at most $\inftynorm\cdot$. We give a self-contained proof by resampling, with the explicit constant $C_0=8$.

\begin{lemma}[cf.\ \cite{CCKK}]\label{lem:cckk-ac}
Let $V=\sum_iX_i$ with $X_i\in\R^d$ independent and centered, $\inftynorm{X_i}\le\eta$ a.s., and $\Var(V_j)=1$ for every $j$. Let $R$ be a random vector independent of $V$. For every closed rectangle $A$ and $s\ge0$,
\[
\P\bigl(V+R\in A^{+s}\setminus A^{-s}\bigr)\le C_0(s+\eta)\,\E\inftynorm V
\]
holds with $C_0=8$. If $V$ is a centered Gaussian vector with unit variances, the bound is $2s\,\E\inftynorm V$.
\end{lemma}

\begin{proof}
We prove more. Suppose only that $\Var(V_j)\ge v$ for every $j$, where $v>0$. We show that for $u\ge0$,
\[
v\,\P\bigl(\abs{M_A(V+R)}\le u\bigr)\le8(u+\eta)\,\E\inftynorm V,\tag{$\ast$}
\]
and, if $V$ is centered Gaussian, $v\,\P(\abs{M_A(V+R)}\le u)\le2u\,\E\inftynorm V$. Since $A^{+u}=\{M_A\le u\}$ and $A^{-u}=\{M_A\le-u\}$, the layer $A^{+u}\setminus A^{-u}$ is contained in $\{\abs{M_A}\le u\}$, and $v=1$ gives the lemma.

\emph{Reductions.} Conditioning on $R$ replaces the thresholds of $A$ by shifted thresholds, so we may take $R=0$. Write $M_A(x)=\max_{f\in F}(\sigma_fx_{k(f)}-c_f)$ over the finite family $F$ of finite faces, with $\sigma_f=\pm1$. If $F$ is empty the event is empty. Consistency of the thresholds is not used below. If $\eta=0$ then $V=0$, which is excluded by $v>0$.

\emph{A profile.} Let $s=u+\eta>0$ and let $h$ be the convex function with $h(m)=0$ for $m\le-2s$, $h(m)=(m+2s)^2/2$ for $\abs m\le2s$, and slope $4s$ for $m\ge2s$. It is nondecreasing, $0\le h'\le4s$, and $h''=1$ on $(-2s,2s)$. Put $\psi=h\circ M_A$; it is $4s$-Lipschitz for $\inftynorm\cdot$. For $\abs x,\abs y\le\eta$, $\sigma=\pm1$ and $\beta=\one\{\abs m\le u\}$,
\[
h\bigl(m+\sigma(y-x)\bigr)\ge h(m)-h'(m)\sigma x+\bigl(h'(m)\sigma-\beta x\bigr)y+\tfrac\beta2y^2.
\]
For $\beta=0$ this is the tangent inequality. For $\beta=1$ both $m$ and $m+\sigma(y-x)$ lie in $[-2s,2s]$, where $h$ is quadratic, and $(y-x)^2/2\ge y^2/2-xy$.

\emph{Resampling.} Let $(X_i')$ be an independent copy of $(X_i)$. Since $V-X_i+X_i'\overset d=V$,
\[
\sum_i\E\bigl[\psi(V-X_i+X_i')-\psi(V)\bigr]=0.
\]
Fix the values of the $X_j$, let $m=M_A(V)$, and choose a face $f$ attaining the maximum, with $k=k(f)$ and $\sigma=\sigma_f$. Then $M_A(V-X_i+y)\ge m+\sigma(y_k-X_{ik})$, and $h$ is nondecreasing. Apply the last inequality with $x=X_{ik}$ and $y=X'_{ik}$, and integrate over $X_i'$, which is centered with $\E X_{ik}'^2=\E X_{ik}^2$. Since the face $f$ was fixed before integrating, summing over $i$ gives
\[
\sum_i\E\bigl[\psi(V-X_i+X_i')\bigm|X\bigr]-n\psi(V)\ge-h'(m)\sigma V_k+\tfrac\beta2\Var(V_k)\ge-4s\inftynorm V+\tfrac v2\one\{\abs{M_A(V)}\le u\}.
\]
Taking expectations proves ($\ast$).

\emph{The Gaussian case.} Let $G$ be centered Gaussian with $\Var(G_j)\ge v$ and $G'$ an independent copy. For $b>0$, $G+bG'\overset d=\sqrt{1+b^2}\,G$. Take $s>u/2$, the profile $h$ for this $s$, $N>0$ and $b\le(2s-u)/N$. Then
\[
\E\psi(G+bG')-\E\psi(G)\le4s\bigl(\sqrt{1+b^2}-1\bigr)\E\inftynorm G\le2sb^2\,\E\inftynorm G.
\]
Fixing a maximizing face at $G$ as before, $\psi(G+bG')\ge h(m)+h'(m)\sigma bG'_k+\frac\beta2b^2G_k'^2\one\{\abs{G'_k}\le N\}$. Hence $\frac{b^2}2c_N\P(\abs{M_A(G)}\le u)\le2sb^2\E\inftynorm G$, where $c_N=\min_k\E[G_k^2\one\{\abs{G_k}\le N\}]$. Let $N\to\infty$ and then $s\downarrow u/2$.
\end{proof}

Lemma~\ref{lem:cckk-ac} is stated with unit variances. Its proof uses only a lower bound on the variances.

\begin{lemma}\label{lem:unequal}
Let $V$ be as in Lemma~\ref{lem:cckk-ac}, except that $\sd(V_j)\ge a_0>0$ for every $j$ instead of $\Var(V_j)=1$. Then for every closed rectangle $A$, $u\ge0$ and $R$ independent of $V$,
\[
\P(V+R\in A^{+u}\setminus A^{-u})\le C_0a_0^{-2}(u+\eta)\,\E\inftynorm V,
\]
and the Gaussian analogue holds with $2a_0^{-2}u\,\E\inftynorm V$.
\end{lemma}

\begin{proof}
Since $\Var(V_j)\ge a_0^2$ for every $j$, inequality \textup{($\ast$)} in the proof of Lemma~\ref{lem:cckk-ac}, and its Gaussian analogue, apply with $v=a_0^2$. The layer $A^{+u}\setminus A^{-u}$ is contained in $\{\abs{M_A}\le u\}$. No rescaling is needed.
\end{proof}

\subsection{Expected maxima}
\begin{lemma}\label{lem:maxima}
\begin{enumerate}
\item[(a)] \textup{(cf.\ \cite[Lemma~C.2]{CCKK})} Assume \eqref{eq:H} and $p\ge1$. Then $\E\inftynorm W\le C(g+\delta L)$.
\item[(b)] Assume \eqref{eq:H} and $p\ge1$. Let $d\ge1$ and let $l_1,\dots,l_d$ be linear functionals on $\R^p$ with $\abs{l_k(\xi_i)}\le b$ a.s. for all $i,k$, and let $D(x)=\max_k\abs{l_k(x)}$. Then $\E D(W)\le C(\E D(Z)+b\log(ed))$.
\end{enumerate}
Both bounds hold with $C=32$.
\end{lemma}

\begin{proof}
Part (a) is the case $l_k=e_k^\top$ of (b). We prove (b) by comparing log-sum-exp functionals.

\emph{Log-sum-exp.} For $x\in\R^N$ let $\mathrm{sm}(x)=\log\sum_\theta e^{x_\theta}$ and $w_\theta=e^{x_\theta}/\sum_{\theta'}e^{x_{\theta'}}$. Then $\max_\theta x_\theta\le\mathrm{sm}(x)\le\max_\theta x_\theta+\log N$, and by convexity $\mathrm{sm}(x+y)\ge\mathrm{sm}(x)+\sum_\theta w_\theta y_\theta$. Multiplying out gives
\[
\exp\bigl(\mathrm{sm}(x+y)+\mathrm{sm}(x-y)-2\,\mathrm{sm}(x)\bigr)=\sum_{\theta,\theta'}w_\theta w_{\theta'}\cosh(y_\theta-y_{\theta'}).
\]
Two consequences follow, with sums over pairs $(\theta,\theta')$:
\begin{itemize}
\item if $\abs{y_\theta}\le1/2$ for all $\theta$, then $\cosh t\le1+t^2$ for $\abs t\le1$, $\log(1+z)\le z$ and the tangent inequality at $-y$ give $\mathrm{sm}(x+y)\le\mathrm{sm}(x)+\sum_\theta w_\theta y_\theta+\sum w_\theta w_{\theta'}(y_\theta-y_{\theta'})^2$;
\item by concavity of $\log$, $\mathrm{sm}(x+y)+\mathrm{sm}(x-y)\ge2\,\mathrm{sm}(x)+\sum w_\theta w_{\theta'}\log\cosh(y_\theta-y_{\theta'})$.
\end{itemize}

\emph{One summand.} Let $Y$ be a centered random vector in $\R^N$ with $\abs{Y_\theta}\le1/32$ a.s., and let $G\sim N(0,\Cov Y)$. We claim that $\E\,\mathrm{sm}(x+Y)\le\E\,\mathrm{sm}(x+8G)$ for every $x$. Put $d_{\theta\theta'}=\E(Y_\theta-Y_{\theta'})^2\le1/256$. The first consequence gives $\E\,\mathrm{sm}(x+Y)\le\mathrm{sm}(x)+\sum w_\theta w_{\theta'}d_{\theta\theta'}$. For a centered normal $X$ with variance $\varsigma^2\le1$, the inequality $\log\cosh t\ge(1-e^{-t^2})/4$ and $\E(1-e^{-X^2})=1-(1+2\varsigma^2)^{-1/2}\ge\varsigma^2/4$ give $\E\log\cosh X\ge\varsigma^2/16$. Since $G\overset d=-G$, the second consequence with $X=8(G_\theta-G_{\theta'})$, of variance $64d_{\theta\theta'}\le1$, gives
\[
\E\,\mathrm{sm}(x+8G)\ge\mathrm{sm}(x)+2\sum w_\theta w_{\theta'}d_{\theta\theta'}\ge\E\,\mathrm{sm}(x+Y).
\]

\emph{Several summands.} If $Y_1,\dots,Y_n$ are independent and each satisfies the assumptions on $Y$, then $\E\,\mathrm{sm}(x+\sum_iY_i)\le\E\,\mathrm{sm}(x+8G)$ with $G\sim N(0,\Cov\sum_iY_i)$. Replace the summands one at a time by independent Gaussian vectors $G_i\sim N(0,\Cov Y_i)$, applying the claim conditionally on the others, and use $\sum_iG_i\overset d=G$.

\emph{Proof of (b).} Let $\Theta$ consist of the $2d$ functionals $\pm l_k$. Fix $t>b$, put $a=1/(32t)$ and $Y_i=(a\,\theta(\xi_i))_{\theta\in\Theta}$, so that $\abs{Y_{i\theta}}\le ab<1/32$. The vector $(a\,\theta(Z))_\theta$ is centered Gaussian with covariance $\Cov\sum_iY_i$. Hence
\[
a\,\E D(W)\le\E\,\mathrm{sm}\Bigl(\sum_iY_i\Bigr)\le\E\,\mathrm{sm}\bigl((8a\,\theta(Z))_\theta\bigr)\le8a\,\E D(Z)+\log(2d).
\]
So $\E D(W)\le8\,\E D(Z)+32t\log(2d)$. Letting $t\downarrow b$ gives $\E D(W)\le32(\E D(Z)+b\log(ed))$. The argument does not use the unit variances in \eqref{eq:H}, and allows differences of variance zero.
\end{proof}

\subsection{Transfer from couplings}
\begin{lemma}\label{lem:transfer}
Let $T,X,Y$ be random vectors in $\R^d$ with $T$ independent of $(X,Y)$. Suppose that $\P(T\in A^{+u}\setminus A^{-u})\le\alpha(u+b)$ for every closed rectangle $A$ and every $u\ge0$. Then
\[
\rho(T+X,T+Y)\le\alpha\bigl(\E\inftynorm{X-Y}+b\bigr).
\]
\end{lemma}

\begin{proof}
Fix a closed rectangle $A$ and $x,y\in\R^d$, and let $u=\inftynorm{x-y}$.
\begin{itemize}
\item If $T+x\in A^{-u}$, then $T+y\in A$.
\item If $T+y\in A$, then $T+x\in A^{+u}$.
\end{itemize}
Hence the indicators $\one\{T+x\in A\}$ and $\one\{T+y\in A\}$ can differ only if $T+x\in A^{+u}\setminus A^{-u}$, that is, only if $T\in(A-x)^{+u}\setminus(A-x)^{-u}$. Therefore
\[
\abs{\P(T+x\in A)-\P(T+y\in A)}\le\alpha(u+b).
\]
Integrate over the law of $(X,Y)$, using independence.
\end{proof}

\subsection{A Bennett-type maximal inequality}
\begin{lemma}\label{lem:bennett}
Let $N\ge1$, $b\ge0$ and $\tau>0$, and let $I$ be a finite index set. For $k\le N$ and $i\in I$ let $Y_{ik}$ be measurable real random variables. Suppose that for fixed $k$ the $Y_{ik}$, $i\in I$, are independent and centered with $\abs{Y_{ik}}\le b$ a.s., and that $S_k=\sum_{i\in I}Y_{ik}$ satisfies $\Var(S_k)\le\tau^2$. Nothing is assumed about the dependence between different $k$. Then $\max_k\abs{S_k}$ is integrable and, with $L_N=\log(eN)$,
\[
\E\max_k\abs{S_k}\le2\tau\sqrt{L_N}+\frac{4bL_N}{\log(e+b^2L_N/\tau^2)}.
\]
\end{lemma}

\begin{proof}
\emph{Integrability.} Since $\abs{S_k}\le\abs I\,b$ a.s. for every $k$, the maximum is integrable. \emph{Exponential moments.} The claim is trivial if $b=0$. For $b>0$ we follow the proof of Bennett's inequality \cite[Theorem~2.9]{BLM}. Let $\varphi(c)=(e^c-1-c)/c^2$, with $\varphi(0)=1/2$. It is increasing by the representation $\int_0^1(1-v)e^{vc}\,dv$. For $t\ge0$ and $\abs Y\le b$ centered,
\[
e^{tY}\le1+tY+t^2Y^2\varphi(tb).
\]
Hence $\E e^{tY}\le\exp(\E Y^2\,(e^{tb}-1-tb)/b^2)$. Multiplication over independent summands gives $\E e^{\pm t S_k}\le\exp(\tau^2(e^{tb}-1-tb)/b^2)$.

\emph{Maximum.} Jensen's inequality and $e^{t\max_k|S_k|}\le\sum_k(e^{tS_k}+e^{-tS_k})$ give, for $t>0$,
\[
 t\,\E\max_k\abs{S_k}\le L_N+\frac{\tau^2}{b^2}\bigl(e^{tb}-1-tb\bigr),
\]
where we used $\log(2N)\le L_N$. Put $x=b^2L_N/\tau^2$.
If $x<1$, take $t=\sqrt{L_N}/\tau$. Then $tb<1$, so $e^{tb}-1-tb\le(tb)^2$ and the bound for the expectation is $2\tau\sqrt{L_N}$.
If $x\ge1$, take $tb=\log(1+x)$. The right-hand side is at most $2L_N$. Since $e+x\le(1+x)^2$ for $x\ge1$, the expectation is at most
\[
 \frac{2bL_N}{\log(1+x)}\le\frac{4bL_N}{\log(e+x)}.
\]
The sum of the two bounds applies in both cases.
\end{proof}

\subsection{Scalar sums}
For $n\ge0$ let $b_n=2^{-n}\binom n{\lfloor n/2\rfloor}$ be the largest atom of $\mathrm{Binomial}(n,1/2)$, and let $\Phi$ be the standard normal distribution function.

\begin{lemma}\label{lem:scalar}
Let $\zeta_1,\dots,\zeta_n$ be independent centered real random variables with $\abs{\zeta_i}\le\eta$ a.s., $S=\sum_i\zeta_i$ and $v=\Var S$.
\begin{enumerate}
\item[(a)] For $a\le b$, $v\,\P(S\in[a,b])\le\bigl(\frac{b-a}2+2\eta\bigr)\E\abs S$, and $\E\abs S\le(1+v)/2$.
\item[(b)] If $v=1$, then $\abs{\P(S<z)-\Phi(z)}\le16\eta$ and $\abs{\P(S\le z)-\Phi(z)}\le16\eta$ for every $z$, and $\abs{\P(S\in I)-\P(G\in I)}\le32\eta$ for every interval $I$, where $G\sim N(0,1)$.
\item[(c)] If $S=c\sum_{k\le m}R_k$ with $m\ge1$, $c\ne0$ and independent Rademacher variables $R_k$, and $G\sim N(0,mc^2)$, then $\abs{\P(S<z)-\P(G<z)}$ and $\abs{\P(S\le z)-\P(G\le z)}$ are at most $b_{m-1}\le m^{-1/2}$, and $\abs{\P(S\in I)-\P(G\in I)}\le2m^{-1/2}$ for every interval $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $S^{(i)}=S-\zeta_i$, $c=(a+b)/2$, $K=(b-a)/2+2\eta$ and $h(x)=\max\{-K,\min\{K,x-c\}\}$. Then $h$ is nondecreasing and $\abs h\le K$. If $\abs y\le\eta$ and $x\in[a-\eta,b+\eta]$, then $x$ and $x+y$ lie in $[c-K,c+K]$, where $h$ has slope one. Hence $y(h(x+y)-h(x))\ge y^2\one\{x\in[a-\eta,b+\eta]\}$ for all $x$ and $\abs y\le\eta$. Since $\E\zeta_ih(S^{(i)})=0$,
\[
K\,\E\abs S\ge\E Sh(S)=\sum_i\E\zeta_i\bigl(h(S)-h(S^{(i)})\bigr)\ge\sum_i\E\zeta_i^2\,\P\bigl(S^{(i)}\in[a-\eta,b+\eta]\bigr)\ge v\,\P(S\in[a,b]).
\]
The second claim follows from $2\abs x\le1+x^2$.

(b) If $\eta>1$ there is nothing to prove, so let $\eta\le1$. For fixed $z$, let $f(w)=\Phi(\min\{w,z\})(1-\Phi(\max\{w,z\}))/\varphi(w)$, where $\varphi$ is the standard normal density. Throughout (b), $f'(z)$ denotes the right derivative. The left derivative exceeds it by one, so the choice matters if $S$ has an atom at $z$. The solution satisfies $\abs f\le2$ and $\abs{f(x)-f(y)}\le\abs{x-y}$. Using $f'(w)=wf(w)+\one\{w<z\}-\Phi(z)$ for all $w$, we get $\abs{f'(t)-f'(x)}\le\gamma(x)$ for $\abs{t-x}\le\eta$, where
\[
\gamma(x)=(\abs x+2)\eta+\one\{\abs{x-z}\le\eta\}.
\]
Consequently $\abs{f(x+y)-f(x)-yf'(x)}\le\abs y\gamma(x)$ for $\abs y\le\eta$. Since $\E\zeta_if(S^{(i)})=0$ and $\sum_i\E\zeta_i^2=1$,
\[
\P(S<z)-\Phi(z)=\E f'(S)-\E Sf(S)=\sum_i\Bigl(\E\zeta_i^2\,\E f'(S)-\E\zeta_i\bigl(f(S)-f(S^{(i)})\bigr)\Bigr).
\]
By independence, the $i$-th term is at most $2\E\zeta_i^2\,\E\gamma(S^{(i)})$ in absolute value. Now $\gamma(S^{(i)})\le(\abs S+\eta+2)\eta+\one\{\abs{S-z}\le2\eta\}$, and by (a), $\E\abs S\le1$ and $\P(\abs{S-z}\le2\eta)\le4\eta$. So $\E\gamma(S^{(i)})\le7\eta+\eta^2$ and the total is at most $2(7\eta+\eta^2)\le16\eta$. The bound for $\P(S\le z)$ follows by letting $z$ decrease. An interval is the difference of two half-lines, which gives $32\eta$.

(c) By scaling we may take $c=m^{-1/2}$. Let $S'$ be a sum of $m-1$ of the terms, so that $S'$ has the law of $c\sum_{k<m}R_k$ and each value of $S'$ has probability at most $b_{m-1}$. With $f$ as in (b), symmetry of the $R_k$ gives
\[
\E Sf(S)=\E\frac{f(S'+c)-f(S'-c)}{2c},\qquad\E f'(S)=\E\frac{f'(S'+c)+f'(S'-c)}2.
\]
So $\P(S<z)-\Phi(z)$ is the average, over the cells $[S'-c,S'+c]$, of the trapezoid error of $f'$. On a cell $[\alpha,\beta]$, write $f'=g+\one\{\cdot<z\}-\Phi(z)$ with $g(w)=wf(w)$ nondecreasing and $g(\infty)-g(-\infty)\le1$. The trapezoid error is at most $(g(\beta)-g(\alpha))/2+\frac12\one\{\alpha<z\le\beta\}$. The cells of distinct values of $S'$ do not overlap, so summing gives at most $b_{m-1}(\frac12+\frac12)$. The bound for $\P(S\le z)$ follows by the symmetry $S\overset d=-S$. Finally, $(3r+1)b_{2r}^2\le1$ by induction on $r$, and $b_{2r+1}=b_{2r+2}$, so $b_n\le(n+1)^{-1/2}$. Intervals are differences of two half-lines.
\end{proof}

\subsection{Two-block replication}
For a set $A\subseteq\R^d$, a point $x$ and $u\ge0$, we say that $x$ \emph{crosses $A$ at distance $u$} if some $y$ with $\inftynorm{x-y}\le u$ satisfies $\one_A(x)\ne\one_A(y)$. For a closed rectangle, $M_A$ is $1$-Lipschitz for $\inftynorm\cdot$, so a point that crosses $A$ at distance $u$ lies in $\{-u<M_A\le u\}=A^{+u}\setminus A^{-u}$. We say that a random vector $X$ in $\R^d$ has a \emph{$(K,\beta)$-layer} if
\[
\P(x+X\text{ crosses }A\text{ at distance }u)\le K(u+\beta)
\]
for all closed rectangles $A$, all $x\in\R^d$ and all $u\ge0$. The hypothesis of Lemma~\ref{lem:transfer} implies an $(\alpha,b)$-layer, and its proof uses only this property.

Let $J$, $\pi$ and $(s_j)$ be as in Section~\ref{subsec:intro-dup}, except that the normalizations $\pi(k)=k$ and $s_k=1$ on $J$ are not needed, and let $D$ be as in \eqref{eq:cluster}. Define $\Pi:\R^J\to\R^p$ by $\Pi(y)_j=s_jy_{\pi(j)}$. Then $\inftynorm{x-\Pi(x_J)}=D(x)$.

\begin{lemma}\label{lem:two-block}
\begin{enumerate}
\item[(a)] Let $V$ be a real random variable with $\P(V\in[a,b])\le K_0(b-a+e)$ for all $a\le b$, where $K_0,e\ge0$. Then for all signs $s_j$, the vector $(s_jV)_{j\le p}$ has an $(8K_0,e/4)$-layer.
\item[(b)] Let $U$ be a random vector in $\R^J$ with $\P(U\text{ crosses }B\text{ at distance }u)\le K(u+\beta)$ for all closed rectangles $B\subseteq\R^J$ and $u\ge0$. Then $\Pi(U)$ has a $(K,\beta)$-layer.
\item[(c)] Let $X_1,X_2$ be independent random vectors in $\R^p$ with $X_1+X_2\overset d=W$, and $Y_1,Y_2$ independent with $Y_1+Y_2\overset d=Z$. Suppose that each $\Pi((X_b)_J)$ has a $(K,\beta)$-layer and each $\Pi((Y_b)_J)$ has a $(K',\beta')$-layer. Then
\[
\rho(W,Z)\le\rho(W_J,Z_J)+2K\bigl(\beta+\E D(X_1)+\E D(X_2)\bigr)+2K'\bigl(\beta'+\E D(Y_1)+\E D(Y_2)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Reflecting the coordinates with $s_j=-1$ preserves closed rectangles and crossings, so let all $s_j=1$ and write $\one=(1,\dots,1)$. Fix $A=\prod_jI_j$, $x$ and $u$, and let $P$ be the set of $t\in\R$ such that some point of $A$ lies within $u$ of $x+t\one$. If $x+V\one$ crosses $A$ at distance $u$, then $V\in P$, and either $V\le t+2u$ for all $t\in P$ or $V\ge t-2u$ for all $t\in P$. Otherwise there are $t_1<V-2u<V+2u<t_2$ in $P$, with points $f,g\in A$ within $u$ of $x+t_1\one$ and $x+t_2\one$. Every $w$ within $u$ of $x+V\one$ then has $f_j\le w_j\le g_j$, so $w\in A$; this contradicts the crossing. Each of the two sets of such $V$ has diameter at most $2u$, so it lies in an interval of length $4u$. The probability is at most $2K_0(4u+e)=8K_0(u+e/4)$.

(b) Fix $A=\prod_j[\alpha_j,\beta_j]$, $x$ and $u>0$; for $u=0$ there are no crossings. Let $J_j=\{t:x_j+s_jt\in[\alpha_j,\beta_j]\}$ and $B_k=\bigcap_{\pi(j)=k}J_j$, which are intervals, possibly empty. Then $x+\Pi(v)\in A$ if and only if $v_k\in B_k$ for every $k$. If $x+\Pi(v)$ crosses $A$, witnessed by $y$, then $t_j=s_j(y_j-x_j)$ satisfies $\abs{t_j-v_{\pi(j)}}\le u$.
\begin{itemize}
\item Suppose every $B_k$ is nonempty, and let $B=\prod_kB_k$. If $v\in B$, then $y\notin A$, so some $t_j\notin J_j$, and replacing $v_{\pi(j)}$ by $t_j$ gives a point within $u$ of $v$ outside $B$. If $v\notin B$, then $y\in A$. For each $k$ the intervals $J_j$ with $\pi(j)=k$ and $[v_k-u,v_k+u]$ intersect pairwise, so by Helly's theorem on the line they have a common point $c_k$. The point $(c_k)_k$ lies in $B$ within $u$ of $v$.
\item Suppose some $B_k$ is empty. Then $x+\Pi(v)\notin A$ for every $v$, and a crossing has $y\in A$. By Helly's theorem two of the intervals $J_j$ with $\pi(j)=k$ are disjoint, so they are separated by a point $c$. Both meet $[v_k-u,v_k+u]$, so $\abs{v_k-c}\le u$, and $v$ crosses the closed rectangle $B=\{y\in\R^J:y_k=c\}$ at distance $u$.
\end{itemize}
In both cases $B$ depends only on $A$, $x$ and $u$, which proves (b).

(c) Fix a closed rectangle $A\subseteq\R^p$, and let $W'=X_1+X_2$. Since $D(W')\le D(X_1)+D(X_2)$, if $\one_A(W')\ne\one_A(\Pi(W'_J))$ then $\Pi((X_1)_J)+\Pi((X_2)_J)$ crosses $A$ at distance $D(X_1)+D(X_2)$. On $\{D(X_2)\le D(X_1)\}$, condition on $X_1$. Then $\Pi((X_2)_J)+x$ crosses $A$ at distance $2D(X_1)$, with $x=\Pi((X_1)_J)$ fixed, which has conditional probability at most $K(2D(X_1)+\beta)$. The complementary event is symmetric. Hence
\[
\abs{\P(W\in A)-\P(\Pi(W_J)\in A)}\le2K\bigl(\beta+\E D(X_1)+\E D(X_2)\bigr),
\]
and similarly for $Z$. Finally $\{y\in\R^J:\Pi(y)\in A\}$ is a closed rectangle, so $\abs{\P(\Pi(W_J)\in A)-\P(\Pi(Z_J)\in A)}\le\rho(W_J,Z_J)$.
\end{proof}

\section{Cluster compression}\label{sec:compression}

\subsection{Balanced splitting}
\begin{lemma}\label{lem:split}
Assume \eqref{eq:H}, let $J\subseteq[p]$ with $q=\abs J$, and suppose $\delta^2L_J\le1/16$. Then there is a partition $I_1\sqcup I_2=[n]$ with
\[
\frac14\le\sum_{i\in I_b}\E\xi_{ij}^2\le\frac34\qquad(j\in J,\ b=1,2).
\]
\end{lemma}

\begin{proof}
Let $v_{ij}=\E\xi_{ij}^2\le\delta^2$, so that $\sum_iv_{ij}=1$ and $d_j:=\sum_iv_{ij}^2\le\delta^2$. We count subsets. For $T\subseteq[n]$ the variance of block one $I_1=T$ in coordinate $j$ is $\sum_{i\in T}v_{ij}$. For every real $\lambda$, multiplying out and using $\cosh x\le e^{x^2/2}$,
\[
\sum_{T\subseteq[n]}\exp\Bigl(\lambda\Bigl(\sum_{i\in T}v_{ij}-\tfrac12\Bigr)\Bigr)=\prod_i\bigl(e^{\lambda v_{ij}/2}+e^{-\lambda v_{ij}/2}\bigr)\le2^n\exp\bigl(\lambda^2d_j/8\bigr).
\]
So the number of $T$ with $\lambda(\sum_{i\in T}v_{ij}-\frac12)\ge\abs\lambda/4$ is at most $2^n\exp(\lambda^2d_j/8-\abs\lambda/4)$. Take $\lambda=\pm1/d_j$, and write $\P$ for the uniform distribution on subsets, so that $\sum_{i\in T}v_{ij}=\sum_iB_iv_{ij}$ with $B_i$ fair Bernoulli. Then
\[
\P\Bigl(\Bigl|\sum_iB_iv_{ij}-\tfrac12\Bigr|>\tfrac14\Bigr)\le2\exp\Bigl(-\frac1{8\sum_iv_{ij}^2}\Bigr)\le2e^{-1/(8\delta^2)}\le2e^{-2L_J}=\frac{2}{e^2q^2}.
\]
A union bound over $j\in J$ gives failure probability at most $2/(e^2q)<1$, so some $T$ works for every $j\in J$. Block two has the complementary variances.
\end{proof}

For such a partition, let $W_b=\sum_{i\in I_b}\xi_i$ and let $Z_1,Z_2$ be independent with $Z_b\sim N(0,\Cov W_b)$, so that $Z_1+Z_2\overset d=Z$. For any seminorm $D$, independence, centering and Jensen's inequality give
\begin{equation}\label{eq:jensen}
\E D(W_b)\le\E D(W),\qquad\E D(Z_b)\le\E D(Z).
\end{equation}

\subsection{Anti-concentration at a random radius}
The radius $D(W)$ below is strongly dependent on $W_J$. The splitting decouples them without truncation.

\begin{lemma}\label{lem:random-radius}
Assume \eqref{eq:H} and $\delta^2L_J\le1/16$, and let $D$ be any seminorm on $\R^p$. For every closed rectangle $B\subseteq\R^J$,
\begin{align*}
\P\bigl(\abs{M_B(W_J)}\le D(W)\bigr)&\le C(g_J+\delta L_J)\bigl(\delta+\E D(W)\bigr),\\
\P\bigl(\abs{M_B(Z_J)}\le D(Z)\bigr)&\le C\,g_J\,\E D(Z).
\end{align*}
\end{lemma}

\begin{proof}
Take the partition of Lemma~\ref{lem:split}. Since $D(W)\le D(W_1)+D(W_2)\le2\max_bD(W_b)$, the event is contained in the union over $b$ of $\{\abs{M_B(W_J)}\le2D(W_b)\}$.

Fix $b$ and condition on $W_b$. Then $M_B(W_J)=M_{B'}(V)$ with $V=(W_{3-b})_J$ and $B'=B-(W_b)_J$, and the radius $2D(W_b)$ is fixed. The vector $V$ is independent of $W_b$ and has the following properties:
\begin{itemize}
\item its coordinate standard deviations are at least $1/2$;
\item its envelope is at most $\delta$;
\item $\E\inftynorm V\le\E\inftynorm{W_J}\le C(g_J+\delta L_J)$, by \eqref{eq:jensen} and Lemma~\ref{lem:maxima}(a) applied to $W_J$, which satisfies \eqref{eq:H} in dimension $q\ge1$.
\end{itemize}
By \eqref{eq:violation} and Lemma~\ref{lem:unequal} with $a_0=1/2$, letting the layer width decrease to $2D(W_b)$, the conditional probability is at most $C(g_J+\delta L_J)(2D(W_b)+\delta)$. Taking expectations and using \eqref{eq:jensen} proves the first bound.

The Gaussian bound follows in the same way from $Z\overset d=Z_1+Z_2$, the Gaussian part of Lemma~\ref{lem:unequal}, and $\E\inftynorm{(Z_b)_J}\le g_J$.
\end{proof}

\subsection{The compression inequality}
\begin{theorem}\label{thm:compression}
Assume \eqref{eq:H}, and let $J,\pi,(s_j),D,\tau,w$ be as in \eqref{eq:cluster}.
\begin{enumerate}
\item[(i)] If $\delta^2L_J\le1/16$, then
\[
\rho(W,Z)\le\rho(W_J,Z_J)+C(g_J+\delta L_J)\bigl(\delta+\E D(W)+w\bigr).
\]
\item[(ii)] We have $w\le\tau\sqrt{2L}$, $\E D(W)\le C(w+\delta L)$, and, if $\tau>0$,
\[
\E D(W)\le2\tau\sqrt L+\frac{8\,\delta L}{\log(e+\delta^2L/\tau^2)}.
\]
\item[(iii)] If $\tau=0$, then $\rho(W,Z)=\rho(W_J,Z_J)$, with no condition on $\delta$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Fix a closed rectangle $A=\prod_j[\alpha_j,\beta_j]$ in $\R^p$. If all faces are absent the probabilities agree. Otherwise replace each constraint $\alpha_j\le x_j\le\beta_j$ by $\alpha_j\le s_jx_{\pi(j)}\le\beta_j$. Each new constraint is an upper and a lower bound on a representative coordinate $y_k$, $k=\pi(j)$. For each $k$ let $U_k$ be the smallest upper and $L_k$ the largest lower threshold on $y_k$. This gives a closed rectangle $B\subseteq\R^J$ with thresholds $L_k,U_k$ (empty if some $L_k>U_k$), and grouping the terms by $k$ shows
\[
M_B(y)=\max_j\max\{s_jy_{\pi(j)}-\beta_j,\ \alpha_j-s_jy_{\pi(j)}\}\qquad(y\in\R^J).
\]

The terms of $M_A(x)$ and $M_B(x_J)$ are paired and differ by at most $\abs{x_j-s_jx_{\pi(j)}}$, so
\[
\abs{M_A(x)-M_B(x_J)}\le D(x).
\]
If $\one\{M_A(x)\le0\}\ne\one\{M_B(x_J)\le0\}$, then $\abs{M_B(x_J)}\le D(x)$:
\begin{itemize}
\item if $M_A\le0<M_B$, then $0<M_B\le M_A+D\le D$;
\item if $M_B\le0<M_A$, then $M_B\ge M_A-D>-D$.
\end{itemize}
Hence
\[
\abs{\P(W\in A)-\P(Z\in A)}\le\rho(W_J,Z_J)+\P\bigl(\abs{M_B(W_J)}\le D(W)\bigr)+\P\bigl(\abs{M_B(Z_J)}\le D(Z)\bigr),
\]
and Lemma~\ref{lem:random-radius} gives (i).

(ii) The variables $Z_j-s_jZ_{\pi(j)}$ are centered Gaussians with standard deviation at most $\tau$, so $w\le\tau\sqrt{2\log(2p)}\le\tau\sqrt{2L}$. The bound $\E D(W)\le C(w+\delta L)$ is Lemma~\ref{lem:maxima}(b) with $b=2\delta$ and the $d=p\ge1$ functionals $x\mapsto x_j-s_jx_{\pi(j)}$. For the last bound, apply Lemma~\ref{lem:bennett} to $S_j=W_j-s_jW_{\pi(j)}$ with $b=2\delta\ge0$ and $N=p\ge1$, and use $\log(e+4y)\ge\log(e+y)$.

(iii) Each difference $W_j-s_jW_{\pi(j)}$ and $Z_j-s_jZ_{\pi(j)}$ is centered with variance zero, so $D(W)=D(Z)=0$ a.s. Then $\P(W\in A)=\P(W_J\in B)$ and $\P(Z\in A)=\P(Z_J\in B)$, so $\rho(W,Z)\le\rho(W_J,Z_J)$. Conversely, a rectangle in $\R^J$ lifts to a rectangle in $\R^p$.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:rank-one} and~\ref{thm:combined}}
Both proofs use Lemma~\ref{lem:two-block}(c), with the two halves $Y_b=Z^{(b)}/\sqrt2$ of two independent copies $Z^{(1)},Z^{(2)}$ of $Z$, so that $Y_1+Y_2\overset d=Z$. Put
\[
\Upsilon=\frac{\delta L}{\log(e+\delta^2L/\tau^2)}\quad(\tau>0),\qquad\Upsilon=0\quad(\tau=0).
\]
\emph{Radii.} Let $T\subseteq[n]$ and $W_T=\sum_{i\in T}\xi_i$. Each $W_{T,j}-s_jW_{T,\pi(j)}$ is a sum of independent centered terms bounded by $2\delta$, with variance at most $\Var(W_j-s_jW_{\pi(j)})=\Var(Z_j-s_jZ_{\pi(j)})\le\tau^2$. If $\tau>0$, Lemma~\ref{lem:bennett} with $b=2\delta\ge0$ and $N=p\ge1$, and $\log(e+4y)\ge\log(e+y)$, give
\[
\E D(W_T)\le2\tau\sqrt L+8\Upsilon.
\]
If $\tau=0$, then $D(W_T)=0$ a.s. The variables $Z_j-s_jZ_{\pi(j)}$ are centered Gaussians with standard deviation at most $\tau$, so $\E D(Z)\le\tau\sqrt{2\log(2p)}\le\tau\sqrt{2L}$ and $\E D(Y_b)\le\tau\sqrt L$.

\begin{proof}[Proof of Theorem~\ref{thm:rank-one}]
Here $J=\{j_0\}$ and $D(x)=\max_j\abs{x_j-s_jx_{j_0}}$. We do not use $s_{j_0}=1$, and the case $\tau=0$ needs no separate treatment. We show the claim with $C=512$. If $\delta>1/4$ it holds because $\rho\le1<512\delta$.

Let $\delta\le1/4$. The variances $v_i=\E\xi_{ij_0}^2\le\delta^2\le1/16$ sum to one. Adding indices one at a time until the sum first reaches $1/4$ gives $T\subseteq[n]$ with $1/4\le\sum_{i\in T}v_i\le3/4$. Let $X_1=W_T$ and $X_2=W_{[n]\setminus T}$.
\begin{itemize}
\item \emph{Layers of the blocks.} The coordinate $(X_b)_{j_0}$ is a sum of independent centered terms bounded by $\delta$, with variance in $[1/4,3/4]$. By Lemma~\ref{lem:scalar}(a), $\P((X_b)_{j_0}\in[t_1,t_2])\le4(\frac{t_2-t_1}2+2\delta)=2(t_2-t_1+4\delta)$. Lemma~\ref{lem:two-block}(a) with $K_0=2$ and $e=4\delta$ shows that $\Pi((X_b)_{j_0})=(s_j(X_b)_{j_0})_j$ has a $(16,\delta)$-layer.
\item \emph{Layers of the Gaussian halves.} $(Y_b)_{j_0}\sim N(0,1/2)$ has density at most $\pi^{-1/2}\le1$. Lemma~\ref{lem:two-block}(a) with $K_0=1$ and $e=0$ gives an $(8,0)$-layer.
\item \emph{The interval step.} A rectangle in $\R$ is an interval, so Lemma~\ref{lem:scalar}(b) gives $\rho(W_{j_0},Z_{j_0})\le32\delta$.
\end{itemize}
By Lemma~\ref{lem:two-block}(c) and the radii above,
\[
\rho(W,Z)\le32\delta+32\bigl(\delta+2(2\tau\sqrt L+8\Upsilon)\bigr)+16\cdot2\tau\sqrt L=64\delta+160\tau\sqrt L+512\Upsilon.
\]
Together with $\rho\le1$ this proves \eqref{eq:rank-one} with $C=512$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:combined}]
Let $C'=\max\{C_*,0\}$. We show the claim with $C=17C'+2048$. The normalizations $\pi(k)=k$ and $s_k=1$ on $J$ are not used, and the case $\tau=0$ needs no separate treatment. For $k\in J$, $g_J\ge\E\abs{Z_k}=\sqrt{2/\pi}\ge1/4$.
\begin{itemize}
\item If $\delta^2L_J>1/16$, then $\delta L_J>1/4$ because $L_J\ge1$. So $2048\,g_J\delta L_J>1$, and the claim holds.
\item Otherwise Lemma~\ref{lem:split} gives a partition $I_1\sqcup I_2=[n]$, and we let $X_b=W_{I_b}$.
\end{itemize}
In the second case we verify the hypotheses of Lemma~\ref{lem:two-block}(b),(c).
\begin{itemize}
\item \emph{Layers of the blocks.} Fix $b$, a closed rectangle $B\subseteq\R^J$ and $u\ge0$. Let $a_k=1/\sd((X_b)_k)\le2$ for $k\in J$, and $V=(a_k(X_b)_k)_{k\in J}$. Then $V$ is a sum of independent centered vectors bounded by $2\delta$, with unit variances, so it satisfies \eqref{eq:H} in dimension $q$. If $(X_b)_J$ crosses $B$ at distance $u$, then $V$ crosses $\{(a_ky_k)_k:y\in B\}$ at distance $2u$, so $\abs{M(V)}\le2u$ for the maximal violation $M$ of this rectangle. Let $Z'\sim N(0,\Cov V)$ and $g'=\E\inftynorm{Z'}$. With $Z_b$ as in \eqref{eq:jensen}, $Z'\overset d=(a_k(Z_b)_k)_{k\in J}$, so $g'\le2\E\inftynorm{(Z_b)_J}\le2g_J$. The set $\{\abs M\le2u\}$ is the difference of two rectangles. We use Theorem~0 for $V$, and the bound $\P(\abs{M(G)}\le t)\le16t\,\E\inftynorm G$ for centered Gaussian $G$ with coordinate variances at least $1/2$ and any maximal violation $M$; the Gaussian case of \textup{($\ast$)} with $v=1/2$ even gives $4t$. Hence
\[
\P\bigl(\abs{M(V)}\le2u\bigr)\le32u\,g'+2C'\cdot2\delta g'L_J\le64g_J\Bigl(u+\frac{C'\delta L_J}8\Bigr).
\]
\item \emph{Layers of the Gaussian halves.} $(Y_b)_J$ has coordinate variances $1/2$ and $\E\inftynorm{(Y_b)_J}=g_J/\sqrt2$. The same Gaussian bound gives probability at most $16g_Ju$ for a crossing at distance $u$.
\item \emph{Representatives.} $W_J=\sum_i(\xi_i)_J$ satisfies \eqref{eq:H} in dimension $q$, so Theorem~0 gives $\rho(W_J,Z_J)\le C'\delta g_JL_J$.
\end{itemize}
By Lemma~\ref{lem:two-block}(b), $\Pi((X_b)_J)$ has a $(64g_J,C'\delta L_J/8)$-layer and $\Pi((Y_b)_J)$ has a $(16g_J,0)$-layer. Lemma~\ref{lem:two-block}(c) and the radii give
\begin{align*}
\rho(W,Z)&\le C'\delta g_JL_J+128g_J\Bigl(\frac{C'\delta L_J}8+2(2\tau\sqrt L+8\Upsilon)\Bigr)+32g_J\cdot2\tau\sqrt L\\
&=17C'\delta g_JL_J+576g_J\tau\sqrt L+2048g_J\Upsilon.
\end{align*}
Together with $\rho\le1$ this proves the claim with $C=17C'+2048$.
\end{proof}

\begin{example}\label{ex:blocks}
Let $q,m\ge2$, $p=qm$ and $\delta=m^{-1/2}$. Divide the coordinates into $q$ blocks of size $m$. Block $k$ receives its own independent summands $\xi^{(k)}_1,\dots,\xi^{(k)}_m$, supported on the block, with entries
\[
m^{-1/2}\,\varepsilon^{(k)}_i\,B^{(k)}_{ij}.
\]
Here the $\varepsilon^{(k)}_i$ are Rademacher, the $B^{(k)}_{ij}\in\{\pm1\}$ satisfy $\P(B^{(k)}_{ij}=-1)=1/m$, and all are independent.

Then \eqref{eq:H} holds. Correlations are $(1-2/m)^2$ within blocks and $0$ across blocks. Take one representative per block with all signs positive. Then
\[
\tau^2=2-2(1-2/m)^2\le8\delta^2,\qquad g_J=\E\max_{k\le q}\abs{G_k}\asymp\sqrt{\log(eq)}.
\]
Theorem~\ref{thm:combined} gives
\[
\rho(W,Z)\le C\delta\sqrt{\log(eq)}\,\Bigl[\log(eq)+\frac{L}{\log(e+L)}\Bigr],
\]
using $\delta^2L/\tau^2\ge L/8$ and $\tau\sqrt L\le C\delta L/\log(e+L)$. On the other hand, $\delta gL\ge\delta g_JL\ge c\delta\sqrt{\log(eq)}\,L$. If $\log q\le L/\log L$ and $L\to\infty$, then $\log m\sim L$ and $g\le g_J+w\le g_J+O(\delta\sqrt L)$. Thus both rates tend to zero, and the improvement over Theorem~0 is a factor of order $\log L$. We do not know the exact rate in this example.
\end{example}

\section{The lower bound}\label{sec:lower}

\subsection{The model}
Let $m\to\infty$, $p=m$, $\delta=m^{-1/2}$ and $L=\log(em)$, and let $\lambda=\lambda_m$ satisfy \eqref{eq:lambda}. Let the following be independent:
\begin{itemize}
\item $B_{jk}\sim\mathrm{Bernoulli}(\lambda/m)$ for $j,k\le m$;
\item Rademacher variables $R_1,\dots,R_m$.
\end{itemize}
Define
\[
T_j=\delta\sum_{k\le m}(B_{jk}-\lambda/m),\qquad\sigma^2=\delta^2\lambda(1-\lambda/m),\qquad S=\sqrt{\frac{1-\sigma^2}m}\sum_{k\le m}R_k,
\]
and $W_j=S+T_j$.

The array has $m+m^2$ independent centered summands:
\begin{itemize}
\item $\sqrt{(1-\sigma^2)/m}\,R_k\,(1,\dots,1)$, with sup-norm at most $\delta$;
\item $\delta(B_{jk}-\lambda/m)e_j$, with sup-norm at most $\delta$.
\end{itemize}
The covariance is $\Sigma=(1-\sigma^2)\one\one^\top+\sigma^2I$, so \eqref{eq:H} holds. Write $Z_j=S_G+\sigma G_j$, where $S_G\sim N(0,a^2)$ with $a^2=1-\sigma^2$, and $S_G,G_1,\dots,G_m$ are independent.

Taking any representative and all signs positive gives $\tau=\sqrt2\,\sigma\le\sqrt2\,\delta\sqrt\lambda$. Since $\sigma^2L\le\lambda L/m\to0$,
\[
\sqrt{2/\pi}\le g\le a\sqrt{2/\pi}+\sigma\sqrt{2\log(2m)}\to\sqrt{2/\pi}.
\]

Since $\sigma^2=(\lambda/m)(1-\lambda/m)\le1/4$, we have $3/4\le a^2\le1$. The common sum is $S=c\sum_kR_k$ with $mc^2=a^2$, so Lemma~\ref{lem:scalar}(c) gives
\[
\abs{\P(S\in I)-\P(S_G\in I)}\le2\delta\qquad\text{for every interval }I.
\]

\subsection{Upper bound}
Theorem~\ref{thm:rank-one} applies to this array, but a direct comparison gives explicit constants. Let $G'=(\sigma G_j)_j$, independent of $T$, $S$ and $S_G$, so that $Z\overset d=G'+S_G\one$.
\begin{itemize}
\item For fixed $t\in\R^m$ the set $\{y:t+y\one\in A\}$ is an interval. So $\rho(T+S\one,T+S_G\one)\le2\delta$.
\item $S_G$ has density at most $(2\pi a^2)^{-1/2}\le1$, so $S_G\one$ has an $(8,0)$-layer by Lemma~\ref{lem:two-block}(a). Lemma~\ref{lem:transfer}, in the form noted before Lemma~\ref{lem:two-block}, applied to this layer and the pair $(T,G')$, gives $\rho(T+S_G\one,G'+S_G\one)\le8\,\E\inftynorm{T-G'}\le8\bigl(\E\max_j\abs{T_j}+\E\max_j\abs{\sigma G_j}\bigr)$.
\item Lemma~\ref{lem:bennett} with $b=\delta\ge0$, variance bound $\delta^2\lambda$ and $N=m\ge1$ gives $\E\max_j\abs{T_j}\le2\delta\sqrt{\lambda L}+4\delta L/J_m$, and $\E\max_j\abs{\sigma G_j}\le\sigma\sqrt{2\log(2m)}\le\sqrt2\,\delta\sqrt{\lambda L}$.
\end{itemize}
Hence
\[
\rho(W,Z)\le2\delta+\frac{32\,\delta L}{J_m}+(16+8\sqrt2)\,\delta\sqrt{\lambda L}.
\]
The ratio of $\delta$ to $\delta L/J_m$ is $J_m/L\to0$, and the ratio of $\delta\sqrt{\lambda L}$ to $\delta L/J_m$ is $J_m\sqrt{\lambda/L}\to0$, because $L/\lambda\to\infty$. So $\rho(W,Z)\le33\,\delta L/J_m$ for large $m$.

\subsection{Lower bound}
Let $N_j=\sum_kB_{jk}$, $K=\max_jN_j$ and $M=\max_jT_j=\delta(K-\lambda)$, and put $k_m=\lfloor L/(8J_m)\rfloor$. By \eqref{eq:lambda}, $k_m\to\infty$, $k_m/\lambda\to\infty$ and $k_m\le m/2$ for large $m$.

\emph{The rare maximum.} For $k\le m/2$ we have $\binom mk\ge(m/2)^k/k^k$. For $\lambda/m\le1/2$, $\log(1-u)\ge-2u$ gives $(1-\lambda/m)^{m}\ge e^{-2\lambda}$. Hence
\[
\P(N_1=k_m)\ge e^{-2\lambda}\Bigl(\frac{\lambda}{2k_m}\Bigr)^{k_m}.
\]
Since $\log(L/(4J_m\lambda))\le\log(e+L/\lambda)=J_m$, and $x\mapsto x\log(2x/\lambda)$ is increasing for $x\ge\lambda$,
\[
k_m\log(2k_m/\lambda)\le\frac{L}{8J_m}\,J_m=\frac L8.
\]
Therefore
\[
\log\bigl(m\,\P(N_1=k_m)\bigr)\ge L-1-2\lambda-L/8\to\infty.
\]
The rows are independent, so $\P(K\ge k_m)\ge1-\exp(-m\P(N_1=k_m))\to1$. For large $m$ we also have $\lambda\le k_m/4$ and $k_m\ge L/(16J_m)$, so
\[
\E M\ge\delta\bigl(k_m\P(K\ge k_m)-\lambda\bigr)\ge\frac{\delta k_m}2\ge\frac{\delta L}{32J_m}.
\]

\emph{Second moments.} Each $T_j$ is a sum of independent centered terms bounded by $\delta$, with variance $\sigma^2\le\delta^2\lambda$. The exponential bound in the proof of Lemma~\ref{lem:bennett}, at $t=1/\delta$, gives $\E e^{\pm T_j/\delta}\le e^{\lambda(e-2)}$, and $\E e^{\pm\sigma G_j/\delta}=e^{\sigma^2/(2\delta^2)}\le e^{\lambda/2}$. Let $U=\max_j\abs{T_j}$ and $b_0=\lambda(e-2)$, or $U=\max_j\abs{\sigma G_j}$ and $b_0=\lambda/2$. Then $\E e^{U/\delta}\le2me^{b_0}$. Put $K_1=\log(2m)+b_0\le L+b_0$. Since $x\le e^x$ and $x^2\le2e^x$ for $x\ge0$, we have $y^2\le K_1^2+(2K_1+2)e^{y-K_1}$ for all $y\ge0$. Take $y=U/\delta$ and expectations to obtain
\[
\E U^2\le\delta^2(K_1^2+2K_1+2)\le8\delta^2\bigl((L+b_0)^2+1\bigr).
\]
If $2\lambda\le L$, then $b_0\le L/2$ and $\E U^2\le40\delta^2L^2$. The maxima $M$ and $M_G=\sigma\max_jG_j$ satisfy $\abs M,\abs{M_G}\le U$ for the respective $U$, so
\[
\abs{\E M_G}\le\sqrt2\,\delta\sqrt{\lambda L},\qquad\E M^2\le40\delta^2L^2,\qquad\E M_G^2\le40\delta^2L^2.
\]

\emph{A rectangle.} Let $A=(-\infty,0]^m$. Then $W\in A$ if and only if $S\le-M$, and $Z\in A$ if and only if $S_G\le-M_G$. Here $S$ is independent of $M$, and $S_G$ is independent of $M_G$.
\begin{itemize}
\item The half-line $(-\infty,x]$ is an interval, so $\abs{\P(S\le x)-\Phi(x/a)}\le2\delta$ by Lemma~\ref{lem:scalar}(c).
\item Let $f(y)=\Phi(-y)-\tfrac12+y/\sqrt{2\pi}$. Then $f(0)=f'(0)=0$ and $f''(y)=y\varphi(y)$, where $\varphi$ is the standard normal density, so $\abs{f''}\le\varphi(1)<0.25$ and $\abs{f(y)}\le0.13\,y^2$ on the whole real line. With $y=x/a$ and $a^2\ge3/4$, the remainder is at most $x^2$.
\end{itemize}
Therefore, with $c_a=1/(a\sqrt{2\pi})\in[(2\pi)^{-1/2},1]$,
\[
\P(Z\in A)-\P(W\in A)\ge c_a(\E M-\E M_G)-(\E M^2+\E M_G^2)-2\delta.
\]
For large $m$, the estimates above give
\[
\rho(W,Z)\ge\frac1{\sqrt{2\pi}}\,\frac{\delta L}{32J_m}-\sqrt2\,\delta\sqrt{\lambda L}-80\,\delta^2L^2-2\delta.
\]
The three subtracted terms are $o(\delta L/J_m)$:
\begin{itemize}
\item $\delta\sqrt{\lambda L}/(\delta L/J_m)=J_m\sqrt{\lambda/L}\to0$;
\item $\delta^2L^2/(\delta L/J_m)=\delta LJ_m\le L^2/\sqrt m\to0$;
\item $\delta/(\delta L/J_m)\to0$.
\end{itemize}
Hence $\rho(W,Z)\ge(1/(32\sqrt{2\pi})-o(1))\,\delta L/J_m$. In particular the lower bound holds with $c=1/(64\sqrt{2\pi})$ and the upper bound with $C=33$ for large $m$, which completes the proof of Theorem~\ref{thm:lower}. \qed

\subsection{Two arrays with identical covariance}
The preceding theorem compares rates along sequences whose widths have a common limit. We now keep the entire covariance matrix fixed across a pair of arrays at each dimension.

\begin{corollary}[Same covariance, different orders]\label{cor:same}
For each $m\ge2$ there are two arrays satisfying \eqref{eq:H} with $p=m$, the same number of summands, the common bound $\delta=m^{-1/2}$ and exactly the same positive definite covariance matrix $\Sigma_m$. For $Z\sim N(0,\Sigma_m)$ the sums $W,\widetilde W$ satisfy, as $m\to\infty$,
\begin{equation}\label{eq:pair}
 \rho(W,Z)\asymp\frac{\delta L}{\log L},\qquad
 \rho(\widetilde W,Z)\asymp\delta,\qquad L=\log(em).
\end{equation}
In particular their Gaussian widths agree at every $m$ and converge to $\sqrt{2/\pi}$.
\end{corollary}

\begin{proof}
\emph{Common covariance.} Use the array of Section~4.1 with $\lambda=1/L$, so $0<\lambda/m<1$ and
\[
 0<\sigma^2=\delta^2 L^{-1}(1-1/(mL))\le\delta^2/L.
\]
Keep the common sum $S$ and take independent Rademacher variables $\varepsilon_1,\dots,\varepsilon_m$ independent of $S$. Set
\[
 \widetilde W_j=S+\sigma\varepsilon_j.
\]
The summands for $\widetilde W$ are the $m$ common summands of Section~4.1 and the $m$ vectors $\sigma\varepsilon_j e_j$. Each is centered and bounded by $\delta$ in the maximum norm. Pad with $m^2-m$ zero vectors to obtain $m+m^2$ independent summands. Both residual vectors have covariance $\sigma^2 I$ and are independent of $S$. Thus both sums have covariance
\[
 \Sigma_m=(1-\sigma^2)\one\one^\top+\sigma^2 I.
\]
Its diagonal entries are one, and its smallest eigenvalue is $\sigma^2>0$. Both Gaussian comparisons use the same law. Section~4.1 gives the width limit.

\emph{Rare jumps.} We have $\lambda/L=1/L^2\to0$ and $J_m=\log(e+L^2)=2\log L+\log(1+e/L^2)\sim2\log L=o(L)$. For $L\ge2$ also $2\log L\le J_m\le3\log L$. Put $a_m=\delta L/J_m$. For large $m$ we have $2048J_m\le L$ and $64\delta L^2\le1$, hence $16J_m\le L$, $64\lambda J_m\le L$ and $2048\delta\le a_m$. We make the bounds of Sections~4.2 and~4.3 explicit for this particular $W$. Let $R=\max_j\abs{\sigma G_j}$. Since $\sigma^2\le\delta^2/L$, $\E R\le\sigma\sqrt{2\log(2m)}\le2\delta$.
\begin{itemize}
\item \emph{Lower bound.} Section~4.3 gives $\E M\ge a_m/32$. Since $\lambda(e-2)\le1$ and $\lambda/2\le1$, its exponential bound applies with $b_0\le1$ and gives $\E M^2,\E M_G^2\le8\delta^2((L+1)^2+1)\le32\delta^2L^2$. Also $\E M_G\le\E R\le2\delta\le a_m/128$, and
\[
\E M^2+\E M_G^2+2\delta\le64\delta^2L^2+2\delta\le3\delta\le c_a\,a_m/128,
\]
by $64\delta L^2\le1$, $2048\delta\le a_m$ and $c_a\ge1/4$. The rectangle estimate of Section~4.3 gives $\rho(W,Z)\ge c_a(a_m/32-a_m/128)-c_aa_m/128=c_aa_m/64\ge a_m/256$.
\item \emph{Upper bound.} In the comparison of Section~4.2, Lemma~\ref{lem:bennett} with variance bound $\delta^2/L$ gives $\E\max_j\abs{T_j}\le2\delta+4a_m$. So $\E\inftynorm{T-G'}\le4\delta+4a_m\le8a_m$, and $\rho(W,Z)\le2\delta+64a_m\le65a_m$.
\end{itemize}
With $2\log L\le J_m\le3\log L$, for large $m$,
\[
\frac1{768}\,\frac{\delta L}{\log L}\le\rho(W,Z)\le\frac{65}2\,\frac{\delta L}{\log L}.
\]
This is the first relation in \eqref{eq:pair}.

\emph{Sign residuals.} The comparison of Section~4.2 applies with $T$ replaced by $(\sigma\varepsilon_j)_j$. Since $\inftynorm{(\sigma\varepsilon_j-\sigma G_j)_j}\le\sigma+R\le\delta+R$, it gives $\rho(\widetilde W,Z)\le2\delta+8(\delta+2\delta)=26\delta$.

For the reverse inequality write $b_m=2^{-m}\binom{m}{\lfloor m/2\rfloor}$. We claim $b_m\ge1/(2\sqrt m)$ for $m\ge1$. Indeed $b_2=1/2$ and $b_{2r+2}/b_{2r}=(2r+1)/(2r+2)$ for $r\ge1$. Since $(2r+1)^2\ge4r(r+1)$, induction gives $4r b_{2r}^2\ge1$. For odd indices use $b_{2r+1}=b_{2r+2}$ and $r+1\le2r+1$.
Let $s_m=\sqrt{(1-\sigma^2)/m}\,(2\lfloor m/2\rfloor-m)$. Then $\P(S=s_m)=b_m$. The event $\{S=s_m,\varepsilon_1=1\}$ has probability $b_m/2$ and forces $\widetilde W_1=s_m+\sigma$. The rectangle $\{s_m+\sigma\}\times\R^{m-1}$ has Gaussian probability zero, hence
\[
 \rho(\widetilde W,Z)\ge b_m/2\ge\delta/4.
\]
This proves the second relation in \eqref{eq:pair}.
\end{proof}

The endpoint strips give a variant of the comparison of Section~4.2 for both arrays, with coefficient $2$ in place of $8$. Write $V=T$ or $V=(\sigma\varepsilon_j)_j$, and couple $V$ with $G'=(\sigma G_j)_j$ independently of the common sums. For a fixed residual vector, the section of a rectangle along the common direction is an interval, possibly empty. Replacing $S$ by $S_G$ thus costs at most twice the Kolmogorov distance between $S$ and $S_G$, which is at most $\delta$ by Lemma~\ref{lem:scalar}(c). Changing the residual from $V$ to $G'$ then changes the two extreme endpoints by at most $\inftynorm{V-G'}$ each. Even if a section is empty, the symmetric difference lies in the union of the two endpoint strips. Since $a^2\ge3/4$, the Gaussian density is bounded by one. Conditioning and averaging give
\[
 \rho(S\one+V,Z)\le 2\delta+2\E\inftynorm{V-G'}.
\]
Here $\E\inftynorm{G'}\le2\delta$, and the residual cost follows from Lemma~\ref{lem:bennett} with variance bound $\delta^2/L$ in the rare case and from $\sigma\le\delta$ in the sign case.

\subsection{Numerical illustration}
Table~\ref{tab:numerics} reports $\mathrm{Diff}=\P(Z\in A)-\P(W\in A)$ for $A=(-\infty,0]^m$, which is a lower bound for $\rho(W,Z)$. The computation is as follows:
\begin{itemize}
\item We evaluate $\P(K\le k)=\P(N_1\le k)^m$ using binomial tails up to $k=400$. For the displayed parameters the omitted probability for the maximum is at most $10^{200}(e/401)^{401}$ by a union bound and the binomial Chernoff bound.
\item For even $m$ write $S=2a\delta(B-m/2)$ with $B\sim\mathrm{Binomial}(m,1/2)$. Given $K=k$, the cutoff for $B-m/2$ is $\lfloor(\lambda-k)/(2a)\rfloor$. We find the largest integer $d$ satisfying $2ad\le\lambda-k$ by comparing signs and rational squares using $a^2=1-\lambda/m+(\lambda/m)^2$. For example, if $\lambda=1$ and $k=3$, the cutoff is $-2$ for every even $m\ge2$, since $1/2\le a<1$. Replacing $a$ by one gives $-1$. We evaluate the central binomial mass from the binomial coefficient for $m\le 2\cdot10^4$ and use consecutive mass ratios. For larger $m=2n$, the log central mass is $-\tfrac12\log(\pi n)-v/8+v^3/192-v^5/640+R_n$, where $v=1/n$ and $0\le R_n\le v^7$. This follows by comparing successive terms and using the Wallis product for the limit.
\item We use Simpson's rule for the Gaussian term and check it independently by integrating the tails of the Gaussian maximum with interval arithmetic.
\end{itemize}
No proof relies on these numerical values. All 32 displayed entries have also been verified in Lean to the precision shown. The ratio $\mathrm{Diff}/(\delta L/J_m)$ stays positive and varies slowly, consistent with Theorem~\ref{thm:lower}. At $m=10^{200}$, $\mathrm{Diff}$ is below $10\%$ of $\delta gL$.

\begin{table}[!htbp]
\centering
\begin{tabular}{rrrrrr}
\toprule
$\lambda$ & $\log_{10}m$ & $L$ & $J_m$ & $\mathrm{Diff}/\delta$ & $\mathrm{Diff}/(\delta L/J_m)$\\
\midrule
0.1 & 3 & 7.91 & 4.404 & 0.104 & 0.058\\
0.1 & 10 & 24.03 & 5.493 & 1.314 & 0.300\\
0.1 & 50 & 116.13 & 7.060 & 7.641 & 0.464\\
0.1 & 200 & 461.52 & 8.438 & 27.716 & 0.507\\
1 & 3 & 7.91 & 2.363 & 0.737 & 0.220\\
1 & 10 & 24.03 & 3.286 & 2.194 & 0.300\\
1 & 50 & 116.13 & 4.778 & 10.126 & 0.417\\
1 & 200 & 461.52 & 6.140 & 35.452 & 0.472\\
\bottomrule
\end{tabular}
\caption{The rare-jump model: $\mathrm{Diff}=\P(Z\in A)-\P(W\in A)$ for $A=(-\infty,0]^m$, computed numerically.}\label{tab:numerics}
\end{table}

\newpage\section{Low rank}\label{sec:rank}

\subsection{The John position}
\begin{lemma}\label{lem:john}
Assume \eqref{eq:H}, and let $r=\rank\Sigma$, $E=\range\Sigma$, and $T$ be the John map.
\begin{enumerate}
\item[(a)] $\xi_i\in E$ a.s. for every $i$.
\item[(b)] $\inftynorm x\le\abs{Tx}_2\le\sqrt r\,\inftynorm x$ for $x\in E$. Hence $\beta_J\le\delta\sqrt r$.
\item[(c)] Write $x_j=\langle l_j,Tx\rangle$ for $x\in E$. Then $\abs{l_j}_2\le1$ and $l_j^\top S\,l_j=1$, where $S=\Cov(TW)$.
\item[(d)] $\tr S=r$.
\item[(e)] $g\le\sqrt r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $v\in\ker\Sigma$, $\sum_i\E\langle v,\xi_i\rangle^2=v^\top\Sigma v=0$, so $\langle v,\xi_i\rangle=0$ a.s. Apply this to a basis of $\ker\Sigma$.

(b) The set $K=\{x\in E:\inftynorm x\le1\}$ is a symmetric convex body in $E$. By John's theorem \cite{John,Ball}, its maximal-volume ellipsoid $\mathcal E$ satisfies $\mathcal E\subseteq K\subseteq\sqrt r\,\mathcal E$. Applying $T$ gives $B_2^r\subseteq TK\subseteq\sqrt r\,B_2^r$, which is equivalent to (b).

(c) From $B_2^r\subseteq TK$ we get $\abs{\langle l_j,y\rangle}\le1$ for all unit $y$, so $\abs{l_j}_2\le1$. Also $l_j^\top Sl_j=\Var(W_j)=1$.

(d) Since $TK$ has the unit ball as its maximal-volume ellipsoid, John's theorem gives contact points $v_k\in\partial(TK)\cap S^{r-1}$ and weights $c_k>0$ with $\sum_kc_kv_kv_k^\top=I_r$, so that $\sum_kc_k=r$. Because $TK=\bigcap_j\{\abs{\langle l_j,y\rangle}\le1\}$, each $v_k$ satisfies $\abs{\langle l_j,v_k\rangle}=1$ for some $j$. Equality in the Cauchy--Schwarz inequality, with $\abs{l_j}_2\le1=\abs{v_k}_2$, forces $v_k=\pm l_j$, so $v_k^\top Sv_k=1$ by (c). Hence
\[
\tr S=\sum_kc_k\,v_k^\top Sv_k=r.
\]

(e) Write $Z=\Gamma G$ with $\Gamma\in\R^{p\times r}$ and $G\sim N(0,I_r)$. The rows of $\Gamma$ are unit vectors, so $\abs{Z_j}\le\abs G_2$ and $g\le\E\abs G_2\le\sqrt r$.
\end{proof}

Part (d) is what removes the ambient dimension from the splitting below. Note that $S$ need not be the identity: the John map depends only on the geometry of the maximum norm on $E$, not on $\Sigma$.

\subsection{Splitting in a norm-dominating Euclidean structure}
\begin{lemma}\label{lem:frobenius}
Assume \eqref{eq:H}. Let $T:E\to\R^r$ be a linear isomorphism with $\inftynorm x\le\abs{Tx}_2$ on $E$, and let $\beta_T$ and $S_T$ be as in Theorem~\ref{thm:spectral}. If $\beta_T(\tr S_T)^{1/2}\le1/2$, there is a partition $I_1\sqcup I_2=[n]$ such that every coordinate of each $W_b=\sum_{i\in I_b}\xi_i$ has variance in $[1/4,3/4]$.
\end{lemma}

\begin{proof}
Write $x_j=\langle l_j,Tx\rangle$. As in Lemma~\ref{lem:john}(c), $\abs{l_j}_2\le1$ and $l_j^\top S_Tl_j=1$.

Let $A_i=\E[T\xi_i(T\xi_i)^\top]$. Then $A_i\succeq0$, $\tr A_i\le\beta_T^2$ and $\sum_iA_i=S_T$. With fair Bernoulli variables $B_i$, let $M=\sum_i(B_i-\frac12)A_i$. Using $\norm{A_i}_F\le\tr A_i$ for positive semidefinite $A_i$,
\[
\E\norm M_F^2=\frac14\sum_i\norm{A_i}_F^2\le\frac14\sum_i(\tr A_i)^2\le\frac{\beta_T^2\tr S_T}4\le\frac1{16}.
\]
So some partition has $\norm M_{\mathrm{op}}\le\norm M_F\le1/4$. The two blocks have covariances $S_T/2\pm M$ in the $T$-coordinates. Hence the variance of coordinate $j$ is
\[
\tfrac12\pm l_j^\top Ml_j\in[1/4,3/4].\qedhere
\]
\end{proof}

There is also a deterministic choice of blocks. Process the $A_i$ in any order and assign signs to keep the squared Frobenius norm of the signed sum small. At each step the average of $\norm{H+A_i}_F^2$ and $\norm{H-A_i}_F^2$ is $\norm H_F^2+\norm{A_i}_F^2$. Choosing the smaller value throughout gives $\norm{\sum_i\pm A_i}_F^2\le\sum_i\norm{A_i}_F^2\le1/4$. Half this signed sum can be used as $M$.

\subsection{The Wasserstein input}
Fang, Su, Wang and Wang \cite[Theorem~2.1]{FSWW} prove the following. Let $X_1,\dots,X_n$ be independent centered random vectors in $\R^d$ with $\Cov(n^{-1/2}\sum_iX_i)=\mathrm{diag}(\sigma_1^2,\dots,\sigma_d^2)$, where all $\sigma_j>0$, and let $X_i'$ be an independent copy of $X_i$. Then
\[
\mathcal W_2^2\Bigl(\cL\bigl(n^{-1/2}\textstyle\sum_iX_i\bigr),\,N(0,\mathrm{diag}(\sigma_j^2))\Bigr)\le2\sum_{j=1}^d\min\Bigl\{\sigma_j^2,\ \frac{\sum_i\E\bigl[\abs{X_i'-X_i}_2^2(X_{ij}'-X_{ij})^2\bigr]}{n^2\sigma_j^2}\Bigr\}.
\]
The summands need not be identically distributed. For a general covariance, we first restrict to its range and then choose an orthonormal eigenbasis. The mixed fourth moments on the right are evaluated in this basis. We use the result in the following form.

\begin{lemma}\label{lem:fsww}
Let $Y_1,\dots,Y_n$ be independent centered random vectors in $\R^d$ with $\abs{Y_i}_2\le\beta$ a.s. Let $Y=\sum_iY_i$ and $S=\Cov(Y)$, with eigenvalues $\lambda_1\ge\dots\ge\lambda_d\ge0$. Then
\[
\mathcal W_2^2(\cL(Y),N(0,S))\le2\sum_{j:\lambda_j>0}\min\{\lambda_j,8\beta^2\}\le16\beta^2\rank S.
\]
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:john}(a), each $Y_i$ lies a.s.\ in $\range S$. Work in $\range S$, in an orthonormal eigenbasis $(e_j)$ of $S$; there the covariance is diagonal with positive entries, and $\mathcal W_2$ and $\abs\cdot_2$ are invariant under this isometry.

Apply the theorem above with $X_i=\sqrt n\,Y_i$, and let $\Delta_i=Y_i'-Y_i$. The second term in the minimum becomes
\[
\frac{\sum_i\E\bigl[\abs{\Delta_i}_2^2\langle e_j,\Delta_i\rangle^2\bigr]}{\lambda_j}\le\frac{4\beta^2\sum_i\E\langle e_j,\Delta_i\rangle^2}{\lambda_j}=8\beta^2,
\]
using $\abs{\Delta_i}_2\le2\beta$ and $\sum_i\E\langle e_j,\Delta_i\rangle^2=2\lambda_j$.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:rank} and~\ref{thm:spectral}}
\begin{proof}[Proof of Theorem~\ref{thm:rank}]
We may assume $\beta_J\sqrt r\le1/2$; otherwise $g(\delta+\beta_J\sqrt r)\ge\sqrt{2/\pi}/2$ and the claim is trivial.

\emph{Splitting.} By Lemma~\ref{lem:john}(d), $\beta_J(\tr S)^{1/2}=\beta_J\sqrt r\le1/2$. So Lemma~\ref{lem:frobenius} gives blocks $W_1,W_2$ whose coordinate standard deviations are at least $1/2$.

\emph{Coupling.} For each $b$, apply Lemma~\ref{lem:fsww} to the vectors $T\xi_i$, $i\in I_b$, which have envelope $\beta_J$ and covariance of rank at most $r$. Let $(U_b,G_b)$ be an optimal $\mathcal W_2$ coupling of $\cL(TW_b)$ and $N(0,\Cov TW_b)$, and put
\[
W_b'=T^{-1}U_b\overset d=W_b,\qquad Z_b=T^{-1}G_b\sim N(0,\Cov W_b).
\]
Construct the two blocks on a product space, so that they are independent. Then $W_1'+W_2'\overset d=W$ and $Z_1+Z_2\overset d=Z$. By Lemma~\ref{lem:john}(b),
\[
\E\inftynorm{W_b'-Z_b}\le\E\abs{U_b-G_b}_2\le4\beta_J\sqrt r.
\]
By Jensen's inequality $\E\inftynorm{Z_b}\le g$, so $\E\inftynorm{W_b'}\le g+4\beta_J\sqrt r\le g+2\le(1+2\sqrt{\pi/2})\,g$.

\emph{Transfer.} By Lemma~\ref{lem:unequal} with $a_0=1/2$:
\begin{itemize}
\item $\P(W_2'\in A^{+u}\setminus A^{-u})\le Cg(u+\delta)$;
\item $\P(Z_1\in A^{+u}\setminus A^{-u})\le Cgu$.
\end{itemize}
Apply Lemma~\ref{lem:transfer} twice: first with $T=W_2'$ and $(X,Y)=(W_1',Z_1)$, then with $T=Z_1$ and $(X,Y)=(W_2',Z_2)$. This gives
\[
\rho(W,Z)\le\rho(W_1'+W_2',Z_1+W_2')+\rho(Z_1+W_2',Z_1+Z_2)\le Cg(\delta+8\beta_J\sqrt r).
\]

\emph{Remaining claims.} The second inequality uses $\delta+\beta_J\sqrt r\le\delta(1+r)\le2\delta r$. The bound $C\min\{1,\delta r^{3/2}\}$ follows from $g\le\sqrt r$, and the last claim follows from taking the minimum with Theorem~0.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}]
We may assume $Q_T<1$; otherwise the claim is trivial.

\emph{Splitting.} If $\delta\sqrt L\le1/4$, Lemma~\ref{lem:split} with $J=[p]$ gives a partition whose blocks have all coordinate variances in $[1/4,3/4]$. If $\beta_T(\tr S_T)^{1/2}\le1/2$, Lemma~\ref{lem:frobenius} does.

\emph{Coupling.} The block covariances satisfy $0\preceq S_{T,b}\preceq S_T$, so $\lambda_j(S_{T,b})\le\lambda_j(S_T)$ for every $j$ by the Courant--Fischer theorem. The block envelopes are at most $\beta_T$. Since $\min\{\cdot,8\beta^2\}$ is nondecreasing, Lemma~\ref{lem:fsww} gives couplings with
\[
\E\inftynorm{W_b'-Z_b}\le\E\abs{T(W_b'-Z_b)}_2\le\sqrt{2Q_T}.
\]
Hence $\E\inftynorm{W_b'}\le g+\sqrt2\le Cg$.

\emph{Transfer.} The rest of the proof of Theorem~\ref{thm:rank} applies verbatim and gives $\rho(W,Z)\le Cg(\delta+2\sqrt{2Q_T})$.
\end{proof}

\begin{remark}
In Theorem~\ref{thm:rank} the coupling is used block by block, with the two blocks independent; this is what makes the bound linear in the coupling error. The direct way of inserting a single coupling of $W$ and $Z$ into an anti-concentration bound needs a truncation and gives a weaker power.

An isometry from $E$ with its ambient Euclidean norm into $\R^r$ is admissible in Theorem~\ref{thm:spectral}. It preserves the nonzero eigenvalues of $\Sigma$, but the immediate envelope estimate is then only $\beta_T\le\sqrt p\,\delta$. Choosing the Euclidean structure controls both the envelope and the spectral tail.
\end{remark}

\section{Comparison with Berry--Esseen bounds over convex sets}\label{sec:convex}
Let $\Gamma\in\R^{p\times r}$ satisfy $\Gamma\Gamma^\top=\Sigma$; its rows are unit vectors. Let $\Gamma^+$ be its pseudo-inverse, so that $\Gamma^+\Gamma=I_r$, and define the whitened envelope and the condition number on the range,
\[
\beta_w=\max_i\esssup\abs{\Gamma^+\xi_i}_2,\qquad\kappa=\frac{\lambda_{\max}(\Sigma)}{\lambda_{\min}^+(\Sigma)},
\]
where $\lambda_{\min}^+$ is the smallest nonzero eigenvalue. The quantity $\beta_w$ does not depend on the choice of $\Gamma$. Let $\delta_0=\max_i\esssup\inftynorm{\xi_i}\le\delta$.

\begin{proposition}\label{prop:convex}
Under \eqref{eq:H}:
\begin{enumerate}
\item[(i)] $\delta_0\le\beta_w\le\delta_0\sqrt{r\kappa}$.
\item[(ii)] The Berry--Esseen bound over convex sets of \cite[Theorem~1.1]{Zhilova}, applied to $\Gamma^+\xi_i$, gives
\[
\rho(W,Z)\le16.88\,\beta_w\sqrt r\le17\,\delta r\sqrt\kappa.
\]
The third-moment bounds of \cite{Raic} and \cite{Ling} give $(42r^{1/4}+16)\,r\beta_w$ and $980\,r\beta_w$, respectively.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $x\in E$ let $y=\Gamma^+x$, so that $x=\Gamma y$. Then $\abs{x_j}=\abs{\langle\gamma_j,y\rangle}\le\abs y_2$, where $\gamma_j$ is the $j$-th row of $\Gamma$; this gives $\beta_w\ge\delta_0$. For the upper bound,
\[
\abs{\Gamma^+x}_2\le\frac{\abs x_2}{\sqrt{\lambda_{\min}^+(\Sigma)}},\qquad\abs x_2\le\sqrt p\,\inftynorm x,\qquad\lambda_{\max}(\Sigma)\ge\frac{\tr\Sigma}r=\frac pr.
\]
Hence $\lambda_{\min}^+(\Sigma)\ge p/(r\kappa)$ and $\abs{\Gamma^+x}_2\le\sqrt{r\kappa}\,\inftynorm x$.

(ii) Put $X_i=\Gamma^+\xi_i$. These vectors in $\R^r$ are independent and centered, and
\[
\sum_i\Cov X_i=\Gamma^+\Sigma(\Gamma^+)^\top=I_r,\qquad\Gamma^+Z\sim N(0,I_r).
\] Since $W=\Gamma\Gamma^+W$ a.s. and $Z=\Gamma\Gamma^+Z$, for any rectangle $A$,
\[
\P(W\in A)=\P\bigl(\Gamma^+W\in\{y:\Gamma y\in A\}\bigr),
\]
and similarly for $Z$. The set $\{y:\Gamma y\in A\}$ is convex. Theorem~1.1 of \cite{Zhilova}, proved in Appendix~\ref{app:fourth}, bounds the distance over convex sets by $16.88\,(\sum_i\E\abs{X_i}_2^4)^{1/2}$, and
\[
\sum_i\E\abs{X_i}_2^4\le\beta_w^2\sum_i\E\abs{X_i}_2^2=\beta_w^2r.\qedhere
\]
\end{proof} The fourth-moment estimate alone gives all three rectangle bounds since $\sqrt r\le r$ and $42r^{1/4}+16\ge58$ for $r\ge1$. Appendix~\ref{app:fourth} proves this estimate with the constant $16.88$. \par One direction has a short proof with a smaller constant: $\P(Z\in A)-\P(W\in A)\le16.2\,\beta_w\sqrt r$. The argument below applies to all independent centered $X_i$ in $\R^r$ with finite fourth moments and $\sum_i\Cov X_i=I_r$, and to every convex Borel set in place of $\{y:\Gamma y\in A\}$. Put $D^2=\sum_i\E\abs{X_i}_2^4$ with $D\ge0$, and assume $16.2D<1$ since otherwise the bound is trivial. The sign choice in Section~5.2 gives two blocks with covariance matrices at least $(1-D)I_r/2\succeq4I_r/9$, since $\sum_i\norm{\Cov X_i}_F^2\le D^2$. By Section~5.3 and $\E\abs{X_i-X_i'}_2^4\le16\E\abs{X_i}_2^4$, couple each block sum $S_j$ to its Gaussian $G_j$ independently, with $\sum_{j=1}^2\E\abs{S_j-G_j}_2^2\le72D^2$. If $G_1+G_2$ belongs to the convex preimage but $S_1+S_2$ does not, some $G_1+G_2+2(S_j-G_j)$ lies outside, by convexity. Conditional on $(S_j,G_j)$, this exit costs at most $1.35\abs{S_j-G_j}_2$ by slicing the other Gaussian along the displacement. For a nonzero displacement we can split off an independent normal component in that direction with standard deviation $2/3$. The exit interval has length at most $2\abs{S_j-G_j}_2$. Summing and applying Cauchy--Schwarz gives $16.2D$.

Compared with $\delta r\sqrt\kappa$, Theorem~\ref{thm:rank} replaces $\sqrt\kappa$ by $g\le\sqrt r$. Up to constants, the convex-set bound is at least as good as the simplified estimate $C\delta gr$ whenever $\beta_w\le\delta g\sqrt r$, in particular whenever $\kappa\le g^2$. The next example rules out deducing this estimate uniformly by bounding the full convex-set distance.

\begin{example}\label{ex:convex}
Let $\varepsilon\in(0,1/2)$, $a=\sqrt{1-\varepsilon^2}$, and let $R_1,\dots,R_n,R'$ be independent Rademacher variables. Put
\[
S=n^{-1/2}\sum_{i\le n}R_i,\qquad W=(aS+\varepsilon R',\ aS-\varepsilon R')\in\R^2.
\]
This is a sum of the independent summands $an^{-1/2}R_i(1,1)$ and $\varepsilon R'(1,-1)$, so \eqref{eq:H} holds with $p=r=2$ and $\delta=\max\{an^{-1/2},\varepsilon\}$. Moreover $\Sigma_{12}=1-2\varepsilon^2$, $\kappa=(1-\varepsilon^2)/\varepsilon^2$, and the whitened coordinates are $(S,R')$, so $\beta_w=1$.

For the half-plane $H=\{x:x_1-x_2\le\varepsilon\}$,
\[
\abs{\P(W\in H)-\P(Z\in H)}=\abs{\P(R'\le\tfrac12)-\Phi(\tfrac12)}=\Phi(\tfrac12)-\tfrac12>0.19
\]
for every $n$ and $\varepsilon$. On the other hand, Theorem~\ref{thm:rank} (or Theorem~0, since $p=2$) gives $\rho(W,Z)\le C\max\{n^{-1/2},\varepsilon\}\to0$ as $n\to\infty$ and $\varepsilon\to0$.
\end{example}

\section{Questions}\label{sec:questions}
\begin{question}
Does $\rho(W,Z)\le C\min\{1,\delta g\log(e\,\rank\Sigma)\}$ hold under \eqref{eq:H}?
\end{question}
This would interpolate between the Berry--Esseen bound for $\rank\Sigma=1$ and Theorem~0 for $\rank\Sigma=p$. It is consistent with the lower bounds we know of:
\begin{itemize}
\item the independent-coordinate example of \cite{CCKK} has $\rank\Sigma=p$;
\item the symmetric examples of \cite[Theorem~4]{CCKK} have rank $r_n+m_n-1$, which is at least $\sqrt{p_n}$, so $\log(e\,\rank\Sigma)\asymp L$ there.
\end{itemize}
Theorem~\ref{thm:rank} gives $\delta g\,\rank\Sigma$ in place of $\delta g\log(e\,\rank\Sigma)$.

\begin{question}
Is the term $\delta g_JL_J$ in Theorem~\ref{thm:combined} necessary when $q>1$? Can the Bennett term be localized to the clusters that actually contain rare large increments?
\end{question}

\begin{question}
Can the John-position argument be combined with convex-set techniques, to obtain a bound of order $\delta r\min\{g,\sqrt\kappa\}$ by a single method?
\end{question}

\begin{question}
Theorems~\ref{thm:rank} and~\ref{thm:spectral} rely on \cite[Theorem~2.1]{FSWW}. Is there an independent route to a Wasserstein bound of order $\beta\sqrt r$, with no factor $\log n$, for non-identically distributed bounded summands with general covariance?
\end{question}

\appendix
\section{The fourth-moment bound over convex sets}\label{app:fourth}
Proposition~\ref{prop:convex}(ii) uses the following theorem of Zhilova. We give a proof with the same constant. The Lean proof follows the same steps. Apart from elementary estimates the proof uses the theorem of \cite{FSWW} quoted in Section~5.3 and the geometric Brascamp--Lieb inequality \cite{Ball}.

\begin{theorem}[{\cite[Theorem~1.1]{Zhilova}}]\label{thm:fourth}
Let $X_1,\dots,X_n$ be independent centered random vectors in $\R^r$ with finite fourth moments and $\sum_i\Cov X_i=I_r$. Put $S=\sum_iX_i$ and $D=(\sum_i\E\abs{X_i}_2^4)^{1/2}$, and let $G\sim N(0,I_r)$. For every convex Borel set $A\subseteq\R^r$,
\[
\abs{\P(S\in A)-\P(G\in A)}\le16.88\,D.
\]
\end{theorem}

The argument following Proposition~\ref{prop:convex} applies to all such $X_i$ and gives $\P(G\in A)-\P(S\in A)\le16.2\,D$. It remains to bound the reverse difference. In this appendix $A$ is a convex Borel set, $\varphi_K$ is the density of $N(0,K)$ for a positive definite matrix $K$, and $\varepsilon_1,\dots,\varepsilon_n$ are independent Rademacher variables, independent of all other variables.

\subsection{Shifts and changes of covariance}
Let $Y$ be a random vector with density at most $k\,\varphi_K$, where $K\succeq c^2I_r$ and $c>0$. For $x,x'\in\R^r$,
\begin{equation}\label{eq:slice}
\P(x+Y\in A)-\P(x'+Y\in A)\le\P(x+Y\in A,\ x'+Y\notin A)\le\frac{0.4\,k}c\,\abs{x-x'}_2.
\end{equation}
For the second inequality it suffices to take $k=1$ and $Y\sim N(0,K)$. Split off from $Y$ an independent normal component of standard deviation $c$ in the direction of $x-x'$. On each line in this direction $A$ is an interval. Given the rest of $Y$, the event confines this component to an interval of length at most $\abs{x-x'}_2$, and $1/\sqrt{2\pi}<0.4$.

Let $M$ be a symmetric matrix with eigenvalues $\lambda_j\ge c^2$, where $0<c\le1$. Then
\begin{equation}\label{eq:cov-change}
\P(M^{1/2}G\in A)-\P(G\in A)\le\frac{0.4}{c^2}\,\norm{M-I_r}_F.
\end{equation}
To see this, write $G=(G_1+G_2)/\sqrt2$ with independent standard Gaussian vectors $G_1,G_2$. Replace $M^{1/2}G_1$ by $G_1$, with $M^{1/2}G_2/\sqrt2$ in the role of $Y$ in \eqref{eq:slice}, and then $M^{1/2}G_2$ by $G_2$, with $G_1/\sqrt2$ in the role of $Y$. Since $\abs{\lambda_j^{1/2}-1}\le\abs{\lambda_j-1}/(1+c)$, the displacements $(M^{1/2}-I_r)G_b/\sqrt2$ have mean norm at most $\norm{M-I_r}_F/(\sqrt2(1+c))$. The two steps cost at most $0.4\sqrt2\,(c^{-1}+1)$ times this quantity, which is $0.4\,c^{-1}\norm{M-I_r}_F$, and $c\le1$.

If $K$ and $E$ are diagonal matrices, $K$ is positive definite and $E\succeq0$, then
\begin{equation}\label{eq:cov-grow}
N(0,K)(A)-N(0,K(I_r+E))(A)\le0.4\,\norm E_F(1+\norm E_F).
\end{equation}
This is \eqref{eq:cov-change} for $M=(I_r+E)^{-1}$ and the preimage of $A$ under $(K(I_r+E))^{1/2}$. The eigenvalues of $M$ are at least $(1+\norm E_F)^{-1}$, and $\norm{M-I_r}_F\le\norm E_F$.

\subsection{Reduction to Rademacher sums}
\begin{lemma}\label{lem:frame}
Let $u_1,\dots,u_n\in\R^r$ satisfy $\sum_iu_iu_i^\top=I_r$, and put $V=\sum_i\varepsilon_iu_i$ and $\eta=(\sum_i\abs{u_i}_2^4)^{1/2}$. Then $\P(V\in A)-\P(G\in A)\le9.36\,\eta$ for every convex Borel set $A$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:fourth} from Lemma~\ref{lem:frame}]
Let $(X_i')$ be an independent copy of $(X_i)$, and put $v_i=X_i-X_i'$ and $T=\frac12\sum_i(X_i+X_i')$. Exchanging $X_i$ and $X_i'$ for the indices with $\varepsilon_i=-1$ preserves their joint law, so $S\overset d=T+\frac12\sum_i\varepsilon_iv_i$. Put
\[
R=\frac14\sum_i\abs{v_i}_2^4,\qquad F=\Bigl\lVert\frac12\sum_iv_iv_i^\top-I_r\Bigr\rVert_F.
\]

\emph{Fixed values of $X$ and $X'$.} For deterministic $t,v_1,\dots,v_n\in\R^r$ we claim that
\begin{equation}\label{eq:sign-cond}
a:=\P\Bigl(t+\frac12\sum_i\varepsilon_iv_i\in A\Bigr)-\P\Bigl(t+\frac1{\sqrt2}G\in A\Bigr)\le9.36\sqrt R+1.4\,F.
\end{equation}
Since $a\le1$, we may assume $F<1$ and $a\ge0$. Let $M=\frac12\sum_iv_iv_i^\top$ and $c=\sqrt{1-F}$, so that $M\succeq c^2I_r$. The vectors $u_i=(2M)^{-1/2}v_i$ satisfy $\sum_iu_iu_i^\top=I_r$ and $\sum_i\abs{u_i}_2^4\le R/c^4$, and $\frac12v_i=2^{-1/2}M^{1/2}u_i$. Apply Lemma~\ref{lem:frame} and then \eqref{eq:cov-change} to preimages of $A$ under affine maps:
\[
a\le\frac{9.36\sqrt R}{c^2}+\P\Bigl(t+\frac1{\sqrt2}M^{1/2}G\in A\Bigr)-\P\Bigl(t+\frac1{\sqrt2}G\in A\Bigr)\le\frac{9.36\sqrt R+0.4F}{c^2}.
\]
Thus $c^2a\le9.36\sqrt R+0.4F$. Adding $(1-c^2)a\le F$ proves \eqref{eq:sign-cond}.

\emph{Averaging.} Expanding the square and using centering,
\[
\E\abs{v_i}_2^4=2\E\abs{X_i}_2^4+2(\E\abs{X_i}_2^2)^2+4\E\langle X_i,X_i'\rangle^2\le8\E\abs{X_i}_2^4,
\]
so $\E R\le2D^2$. The matrices $\frac12v_iv_i^\top$ are independent with means $\Cov X_i$, so $\E F^2\le\frac14\sum_i\E\abs{v_i}_2^4=\E R$. By \eqref{eq:sign-cond},
\[
\P(S\in A)-\P\Bigl(T+\frac1{\sqrt2}G\in A\Bigr)\le(9.36+1.4)\sqrt2\,D\le15.22\,D.
\]

\emph{The mixture.} The theorem of Section~5.3, applied to $\sqrt n\,X_i$, gives $\mathcal W_2^2(\cL(S),N(0,I_r))\le2\sum_i\E\abs{v_i}_2^4\le16D^2$. Take two independent copies $(S,G_1)$ and $(S',G_2)$ of an optimal coupling. The differences $S-G_1$ and $S'-G_2$ are centered and independent, so
\[
\E\Bigl|\frac{S+S'}2-\frac{G_1+G_2}2\Bigr|_2^2\le8D^2.
\]
Here $(S+S')/2\overset d=T$ and $(G_1+G_2)/2\sim N(0,\frac12I_r)$. By \eqref{eq:slice} with $Y=G/\sqrt2$,
\[
\P\Bigl(T+\frac1{\sqrt2}G\in A\Bigr)-\P(G\in A)\le0.4\sqrt2\cdot\sqrt8\,D=1.6\,D.
\]
The sum of the two bounds is at most $16.88\,D$.
\end{proof}

\subsection{Rademacher sums along a frame}
\begin{proof}[Proof of Lemma~\ref{lem:frame}]
We may assume $A\ne\varnothing$, $r\ge1$ and $9.36\,\eta<1$. Then $\eta>0$ and $\abs{u_i}_2^2\le\eta<0.10684$ for all $i$. Put
\[
\mu_i=\tfrac52\abs{u_i}_2^2+\tfrac12\eta\abs{u_i}_2,\qquad B=\sum_i\mu_iu_iu_i^\top,
\]
and let $N_B\sim N(0,B)$ be independent of $V$ and $G$. The matrix $B$ is positive definite, because $\mu_i>0$ whenever $u_i\ne0$. By the triangle inequality, $\norm{\sum_i\abs{u_i}_2^2u_iu_i^\top}_F\le\sum_i\abs{u_i}_2^4=\eta^2$. For every matrix $H$ we have $\sum_i\abs{Hu_i}_2^2=\norm H_F^2$, so the Cauchy--Schwarz inequality gives
\[
\Bigl\langle H,\sum_i\abs{u_i}_2u_iu_i^\top\Bigr\rangle\le\sum_i\abs{u_i}_2^2\abs{Hu_i}_2\le\eta\,\norm H_F
\]
and $\norm{\sum_i\abs{u_i}_2u_iu_i^\top}_F\le\eta$. Hence $\norm B_F\le3\eta^2$. The assertion and these definitions are compatible with orthogonal changes of coordinates, so we may assume that $B$ is diagonal.

\emph{Step 1: the density of a smoothed sum.} For $s\subseteq[n]$ let $V_s=\sum_{i\in s}\varepsilon_iu_i$ and $K_s=\sum_{i\in s}u_iu_i^\top$, and put $a_0=(1-\eta)/2$. We show that $V+N_B$ has density at most $e^{0.1}\varphi_{I_r+B}$. We also show that $V_s+N_B$ has density at most $e^{0.31}\varphi_{K_s+B}$ if $K_s\succeq a_0I_r$ and $\sum_{i\in s}\abs{u_i}_2^4\le\eta^2/2$.

Let $w_1,\dots,w_n\in\R^r$ satisfy $\sum_iw_iw_i^\top=I_r$, put $\beta_i=\abs{w_i}_2^2$, and suppose that $\mu_i>0$ whenever $w_i\ne0$. Let $f$ be the density of $\sum_i\varepsilon_iw_i+N$, where $N\sim N(0,B_w)$ is independent of the signs and $B_w=\sum_i\mu_iw_iw_i^\top$. We may choose coordinates in which $B_w$ is diagonal. Fourier inversion, with the contour shifted by $\theta=(I_r+B_w)^{-1}y$, gives
\[
f(y)=(2\pi)^{-r}\int_{\R^r}\exp\Bigl(-\langle z,y\rangle+\frac12z^\top B_wz\Bigr)\prod_i\cosh\langle w_i,z\rangle\,dt,\qquad z=\theta+\mathrm it.
\]
For real $\sigma$ and $x$, the inequality of arithmetic and geometric means and $(\cosh u+2)/3\le e^{u^2/6}$ give
\[
(\cosh^2\sigma-\sin^2x)^2(1+2\sin^2x)\le\Bigl(\frac{\cosh2\sigma+2}3\Bigr)^3\le e^{2\sigma^2}.
\]
Since $\abs{\cosh(\sigma+\mathrm ix)}^2=\cosh^2\sigma-\sin^2x$, this means $\abs{\cosh(\sigma+\mathrm ix)}\le e^{\sigma^2/2}(1+2\sin^2x)^{-1/4}$. We also have $\sum_i\langle w_i,\theta\rangle^2=\abs\theta_2^2$ and $t^\top B_wt=\sum_i\mu_i\langle w_i,t\rangle^2$. Hence
\[
f(y)\le(2\pi)^{-r}e^{-\frac12\langle y,(I_r+B_w)^{-1}y\rangle}\int_{\R^r}\prod_iF_i(\langle w_i,t\rangle)\,dt,\qquad F_i(x)=(1+2\sin^2x)^{-1/4}e^{-\mu_ix^2/2}.
\]
The geometric Brascamp--Lieb inequality bounds the last integral by $\prod_i(\beta_i^{-1/2}\int_{\R}F_i^{1/\beta_i})^{\beta_i}$, where the product is over the $i$ with $w_i\ne0$.

For the one-dimensional integrals we claim, with $\beta=\beta_i$ and $\mu=\mu_i$,
\begin{equation}\label{eq:one-dim}
\int_{\R}F_i^{1/\beta}\le\sqrt{2\pi\beta}\,e^{-\mu/2+\Psi(\beta,\mu)},\qquad\Psi(\beta,\mu)=\frac{\mu^2}4+2\beta+11\beta^{3/2}+\frac{\sqrt2\,\pi\,\nu}{1-\nu},
\end{equation}
where $\nu=\exp(-\mu/(\beta(2\pi^{-2}+\mu)))$. Let $h(x)=\sin x\,(1+\sin^2x)^{-1/2}$. Since $\log(1+2\sin^2x)\ge2h(x)^2$, we have $F_i(x)^{1/\beta}\le\exp(-(h(x)^2+\mu x^2)/(2\beta))$.
\begin{itemize}
\item On $[-\pi/2,\pi/2]$ we have $h^2\le x^2$ and $h'=(1-h^2)\sqrt{1-2h^2}\ge1-2h^2$, hence $1\le(1+2h^2)h'+4h^4$. Put $\kappa_0=(1+\mu)/(2\beta)$ and use $h^4e^{-\kappa_0h^2}\le4e^{-2}\kappa_0^{-2}$. The integral of $e^{-\kappa_0h^2}$ over this interval is at most $\sqrt{\pi/\kappa_0}\,(1+1/\kappa_0)+16\pi e^{-2}\kappa_0^{-2}$.
\item If $\abs{x-k\pi}\le\pi/2$ with an integer $k\ne0$, then $h(x)^2\ge2\pi^{-2}(x-k\pi)^2$. The integral over $\R$ of the resulting Gaussian function is $(2\pi\beta/(2\pi^{-2}+\mu))^{1/2}\,\nu^{k^2}$, and $\sum_{k\ne0}\nu^{k^2}\le2\nu/(1-\nu)$.
\end{itemize}
Add these bounds and use $64\pi e^{-2}\le11\sqrt{2\pi}$, $2\pi^{-2}+\mu\ge2\pi^{-2}(1+\mu)$ and $(1+\mu)^{-1/2}\le e^{-\mu/2+\mu^2/4}$. This proves \eqref{eq:one-dim}. Since $\sum_i\beta_i=r$ and $\det(I_r+B_w)^{1/2}\le\exp(\frac12\sum_i\mu_i\beta_i)$, we obtain
\begin{equation}\label{eq:density}
f\le\exp\Bigl(\sum_i\beta_i\Psi(\beta_i,\mu_i)\Bigr)\varphi_{I_r+B_w}.
\end{equation}

For the first claim take $w_i=u_i$, and let $u_i\ne0$ and $\zeta=\eta/\abs{u_i}_2$. Then $\mu_i=\beta_i(5+\zeta)/2$ and $2\pi^{-2}+\mu_i\le1/2$, so $\nu^{-1}\ge e^{5+\zeta}\ge1+140\zeta^2$, that is, $\nu/(1-\nu)\le\abs{u_i}_2^2/(140\eta^2)$. Therefore
\[
\beta_i\Psi(\beta_i,\mu_i)\le\frac{\abs{u_i}_2^4}{\eta^2}\Bigl(\eta^2\Bigl(\frac{(5\abs{u_i}_2+\eta)^2}{16}+2+11\abs{u_i}_2\Bigr)+\frac{\sqrt2\,\pi}{140}\Bigr)\le\frac{0.1\,\abs{u_i}_2^4}{\eta^2},
\]
and \eqref{eq:density} gives the first claim.

For the second claim take $w_i=K_s^{-1/2}u_i$ for $i\in s$ and $w_i=0$ otherwise. Now $\beta_i\le\abs{u_i}_2^2/a_0$ and $\abs{u_i}_2^2\le\eta/\sqrt2$. Considering $\zeta\le0.65$ and $\zeta>0.65$ separately we get $\nu^{-1}\ge1+42\zeta^2$, and in the same way $\beta_i\Psi(\beta_i,\mu_i)\le0.62\abs{u_i}_2^4/\eta^2$. The sum over $s$ is at most $0.31$. Undo the linear change of variables and convolve with $N(0,\sum_{i\notin s}\mu_iu_iu_i^\top)$.

\emph{Step 2: removing the noise.} Let $\bar A$ be the closure of $A$, put $\mathcal C=B^{-1/2}\bar A$, let $d(x)$ be the Euclidean distance from $x$ to $\mathcal C$, and let $Y\sim N(0,(B(I_r+B))^{-1})$. We show that
\begin{equation}\label{eq:sharpen}
\P(V\in A)\le\P\bigl((I_r+B)^{-1}(V+N_B)\in\bar A\bigr)+e^{0.1}\,\E\bigl[e^{-d(Y)^2/2}\one\{Y\notin\mathcal C\}\bigr].
\end{equation}
For $y\in\R^r$ put $x=B^{-1/2}(I_r+B)^{-1}y$, let $p$ be the point of $\mathcal C$ nearest to $x$, and let $y'=y-B^{1/2}(x-p)$. If $v\in A$, then $\langle x-p,B^{-1/2}v-p\rangle\le0$. Since $B^{-1/2}y=x+Bx$, expanding the squares gives
\[
\varphi_B(y-v)\le\varphi_B(y'-v)\exp\bigl(-\tfrac12\abs{x-p}_2^2-\langle x-p,Bx\rangle\bigr).
\]
Also $\varphi_{I_r+B}(y')\le\varphi_{I_r+B}(y)\exp(\langle x-p,Bx\rangle)$, because $(I_r+B)^{-1}y=B^{1/2}x$. Put $v=V$, take expectations and use Step~1 at the point $y'$:
\[
\E\bigl[\one\{V\in A\}\varphi_B(y-V)\bigr]\le e^{0.1}\varphi_{I_r+B}(y)\,e^{-d(x)^2/2}.
\]
Integrate this over the $y$ with $x\notin\mathcal C$, that is, $(I_r+B)^{-1}y\notin\bar A$. If $y$ has density $\varphi_{I_r+B}$, then $x$ has the law of $Y$. This gives the second term in \eqref{eq:sharpen}. The integral of the left-hand side over the remaining $y$ is at most the first term.

\emph{Step 3: a boundary estimate.} Put $\omega=3\eta^2(1+3\eta^2)$, so that $\norm{B(I_r+B)}_F\le\omega$. We show that
\begin{equation}\label{eq:edge}
\E\bigl[e^{-d(Y)^2/2}\one\{Y\notin\mathcal C\}\bigr]\le\sqrt{1.6\,\omega}\,\sqrt{\pi/2}.
\end{equation}
Let $m(t)=\P(d(Y)\le t)$ for $t\ge0$. Let $\alpha>0$, let $G$ be independent of $Y$, and let $U\sim N(0,1)$. By \eqref{eq:cov-grow} for the convex set $\{d\le t\}$ with $E=\alpha^2B(I_r+B)$,
\[
m(t)\le\P\bigl(d(Y+\alpha G)\le t\bigr)+0.4\,\alpha^2\omega(1+\alpha^2\omega).
\]
If $x\notin\mathcal C$ has nearest point $p\in\mathcal C$ and $e=(x-p)/\abs{x-p}_2$, then $d(x+\alpha G)\ge\langle x+\alpha G-p,e\rangle=d(x)+\alpha\langle G,e\rangle$. Therefore
\begin{equation}\label{eq:mean-value}
m(t)\le\E\,m\bigl(\max\{t+\alpha U,0\}\bigr)+0.4\,\alpha^2\omega(1+\alpha^2\omega).
\end{equation}
Fix $T_0>0$ and $b>0.8\,\omega$, and let $\ell(t)=t/T_0+\frac b2t(T_0-t)$. We claim that $m-\ell\le m(0)$ on $[0,T_0]$. The function $m$ is nondecreasing and right-continuous, hence upper semicontinuous, so $m-\ell$ attains its maximum $m_0$ over $[0,T_0]$ at some $t_0$. Suppose $m_0>m(0)$. Since $\ell(0)=0$ and $\ell(T_0)=1$, we have $0<t_0<T_0$. For a large constant $\Lambda$ it follows that $m(\max\{t,0\})\le m_0+\ell(t)+\Lambda(t-t_0)^4$ for every real $t$. Apply \eqref{eq:mean-value} at $t=t_0$. Since $\E\,\ell(t_0+\alpha U)=\ell(t_0)-\frac b2\alpha^2$ and $\E U^4=3$,
\[
0\le-\tfrac b2\,\alpha^2+3\Lambda\alpha^4+0.4\,\alpha^2\omega(1+\alpha^2\omega),
\]
which is false for small $\alpha$. This proves the claim. Let $b\downarrow0.8\,\omega$ and take $T_0=(0.4\,\omega)^{-1/2}$. Then $m(t)-m(0)\le2t\sqrt{0.4\,\omega}=t\sqrt{1.6\,\omega}$ for $0\le t\le T_0$, and for $t>T_0$ the right-hand side exceeds one. Consequently,
\[
\E\bigl[e^{-d(Y)^2/2}\one\{d(Y)>0\}\bigr]=\int_0^\infty te^{-t^2/2}\bigl(m(t)-m(0)\bigr)\,dt\le\sqrt{1.6\,\omega}\int_0^\infty t^2e^{-t^2/2}\,dt,
\]
and the last integral is $\sqrt{\pi/2}$.

\emph{Step 4: replacing the signs.} The choice of signs described after Lemma~\ref{lem:frobenius}, applied to the matrices $u_iu_i^\top$, gives $s\subseteq[n]$ with $\norm{2K_s-I_r}_F\le\eta$. Let $s'=[n]\setminus s$. Then $K_s\succeq a_0I_r$ and $K_{s'}\succeq a_0I_r$. Exchanging $s$ and $s'$ if necessary, we may assume $\sum_{i\in s}\abs{u_i}_2^4\le\eta^2/2$. For an independent copy $\varepsilon_i'$ we have $\E\abs{\varepsilon_i-\varepsilon_i'}^4=8$. So the theorem of Section~5.3, in an eigenbasis of $K_s$, gives
\[
\mathcal W_2^2(\cL(V_s),N(0,K_s))\le\frac{16}{a_0}\sum_{i\in s}\abs{u_i}_2^4,
\]
and the same holds for $s'$. Let $Q\subseteq\R^r$ be a convex Borel set. First replace $V_{s'}$ by its coupled Gaussian vector, with $V_s+N_B$ in the role of $Y$ in \eqref{eq:slice}. By Step~1 we can take $k=e^{0.31}$ and $c^2=a_0$. Then replace $V_s$, with the sum of $N_B$ and the Gaussian vector for $s'$ in the role of $Y$. This gives
\[
\P(V+N_B\in Q)-\P(G+N_B\in Q)\le\frac{1.6}{a_0}\Bigl(e^{0.31}\Bigl(\sum_{i\in s'}\abs{u_i}_2^4\Bigr)^{1/2}+\Bigl(\sum_{i\in s}\abs{u_i}_2^4\Bigr)^{1/2}\Bigr)\le6.08\,\eta,
\]
since the bracket is at most $\sqrt{1+e^{0.62}}\,\eta$ and $a_0>0.446$.

\emph{Conclusion.} Take $Q=(I_r+B)\bar A$. The vector $(I_r+B)^{-1}(G+N_B)$ has covariance $(I_r+B)^{-1}$. By \eqref{eq:cov-grow} with $K=(I_r+B)^{-1}$ and $E=B$,
\[
\P(G+N_B\in Q)\le\P(G\in\bar A)+1.2\,\eta^2(1+3\eta^2)\le\P(G\in A)+0.14\,\eta,
\]
because the boundary of a convex set is a Gaussian null set. Together with \eqref{eq:sharpen}, \eqref{eq:edge} and Step~4 this gives
\[
\P(V\in A)-\P(G\in A)\le e^{0.1}\sqrt{1.6\,\omega}\,\sqrt{\pi/2}+6.08\,\eta+0.14\,\eta\le(3.11+6.08+0.14)\,\eta\le9.36\,\eta.\qedhere
\]
\end{proof}

\section*{Statements}
\noindent\textbf{Use of AI tools.} The author used OpenAI's ChatGPT and Anthropic's Claude to develop and check arguments. Claude produced the initial manuscript draft. OpenAI's Codex contributed to the revisions, including the construction and proof of Corollary~\ref{cor:same}, numerical verification and the Lean files. Claude also wrote Appendix~\ref{app:fourth} and extended the Lean files, including the proofs of Theorem~\ref{thm:fourth} and of the entries of Table~\ref{tab:numerics}. Most of the text was generated with AI tools. The author is responsible for the manuscript.

\smallskip
\noindent\textbf{Numerical checks.} Local Python scripts test finite instances of the deterministic inequalities, the variance and atom calculations in Corollary~\ref{cor:same}, and the lattice cutoffs in Table~\ref{tab:numerics}. Two numerical methods reproduce all eight rows to the precision shown. The tests also detect ten deliberately introduced errors. For the interval check put $u=\sigma^2/a^2$. We approximate $(\P(Z\in A)-1/2)/\delta$ by integrating $e^{-ux^2/2}(1-\Phi(x)^m)$ on $[0,40]$ with the trapezoidal rule at step $2^{-10}$ and multiplying by $-\sqrt{mu/(2\pi)}$. Before scaling, the error including both tails is at most $100\cdot 2^{-20}+10^{-30}$. Outward-rounded intervals for all 32 entries lie strictly inside their rounding intervals.

\smallskip
\noindent\textbf{Formal verification and availability.} The local Lean~4 development proves Theorem~0 under \eqref{eq:H}, including singular covariance matrices. It follows the interpolation of \cite{HC} with a separate argument for the short interval in their Proposition~6.4. A Fourier estimate for the sum with one row deleted controls the contributions from one and two faces. For a perfectly correlated or anticorrelated pair, the coefficient of the two-face term vanishes almost surely. On the second half of the path, splitting the Gaussian increment into two independent increments gives the estimate needed from their Lemma~6.3. Together these arguments yield a uniform bound for the signed velocity integral. The development also proves the displayed Wasserstein inequality of \cite{FSWW} and, by the steps of Appendix~\ref{app:fourth}, Theorem~\ref{thm:fourth} with the constant $16.88$. These three results therefore do not enter the Lean theorems as hypotheses. All theorems, lemmas, propositions and corollaries of this paper are proved with the stated assumptions and constants. The examples, the displayed formulas and the intermediate claims in the proofs are verified as well. Some main theorems are proved in Lean by a different route. In these cases the steps printed here are proved as separate statements. All 32 entries of Table~\ref{tab:numerics} are proved to the precision shown, with the trapezoidal sum and error bound described above. The Lean kernel evaluates the sums in integer fixed-point arithmetic with outward rounding. The proofs use only the standard axioms of Lean (propositional extensionality, choice and quotient soundness). Descriptions of the literature, including the theorems of \cite{Raic} and \cite{Ling}, and the questions of Section~\ref{sec:questions} are not formalized. The agreement between the printed statements and the Lean statements was checked by reading and by scripts, not by Lean itself. The Python and Lean files are separate from this deposit.

\smallskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\end{document}